\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[margin=2.9cm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{xcolor}
\definecolor{NavyBlue}{RGB}{0,52,116}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=NavyBlue,urlcolor=NavyBlue]{hyperref}
\hypersetup{pdftitle={Coupling two Wilf--Zeilberger seeds},pdfauthor={Alex Example}}
\newtheorem{theorem}{Theorem}
\theoremstyle{definition}
\newtheorem{example}{Example}

\newcommand{\B}{\mathrm B}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title[Coupling two Wilf--Zeilberger seeds]{Coupling two Wilf--Zeilberger seeds}
\author{Linhao Wang}
\address{Zhejiang University, Hangzhou, China}
\email{temultiple@zju.edu.cn}
\date{}
\begin{document}

\begin{abstract}
We couple two Wilf--Zeilberger seeds by letting one summation index
act as a parameter of the other seed. Three one-variable certificates
give a double telescoping identity. For two Gauss seeds, reflection
reduces its boundary to two axes and a corner. Eliminating the axes
gives a six-parameter series with inverse cubes of central binomial
coefficients. Ordinary Taylor coefficients give harmonic number
identities through weight eight, including formulas of Sun at
weights five and six. At the half-integer shift we obtain a cosine
deformation of Ramanujan's series for $16/\pi$ and harmonic sums
involving $\log 2$, $\zeta(3)$ and Catalan's constant. We determine
the dimensions of the coefficient spaces at the origin through
degree six.
\end{abstract}
\maketitle

\section{Coupling two seeds}

A Wilf--Zeilberger (WZ) pair converts a shift in a parameter into a
difference in a summation index \cite{WZ,WZmulti}. A hypergeometric
term is a WZ seed if every integral shift direction in its parameters
and summation index admits such a pair \cite{AuSeed,Au}.

We let the parameters of the first seed vary with both the outer
index $n$ and the summation index $j$ of the second seed. The first
variation supplies the usual telescoping term. The second gives the
correction $-M N(n,j+1)$ in \eqref{eq:couple}.

Write $\Delta_k f(k)=f(k+1)-f(k)$. For $\Delta_nP=\Delta_iL$,
the quotient $L/P$, when rational, is called a certificate.
The product rule below also applies to limits of seeds.

\begin{theorem}[Coupling rule]\label{thm:coupling}
Let $P,L,M$ depend on $n,i,j$ and let $Q,N$ depend only on $n,j$.
Suppose
\begin{equation}\label{eq:three}
 \Delta_nP=\Delta_iL,\qquad \Delta_jP=\Delta_iM,\qquad
 \Delta_nQ=\Delta_jN .
\end{equation}
Then
\begin{equation}\label{eq:couple}
 \Delta_n(PQ)
 =\Delta_i\bigl[LQ(n+1,j)-MN(n,j+1)\bigr]+\Delta_j(PN).
\end{equation}
Let $S_n=\sum_{i,j\ge0}P(n,i,j)Q(n,j)$. Suppose that this sum and
the two boundary sums below converge absolutely and that the contributions
from $i=K$ and $j=K$ tend to zero as $K\to\infty$. Then
\begin{equation}\label{eq:boundary}
 S_n-S_{n+1}
 =\sum_{j\ge0}\bigl[LQ(n+1,j)-MN(n,j+1)\bigr]_{i=0}
 +\sum_{i\ge0}\bigl[PN\bigr]_{j=0}.
\end{equation}
If $S_n\to0$, summing the right side over $n\ge0$ gives $S_0$.
\end{theorem}
\begin{proof}
By the discrete product rule,
\[
 \Delta_n(PQ)=(\Delta_i L)Q(n+1,j)+\Delta_j(PN)-(\Delta_jP)N(n,j+1).
\]
Replace $\Delta_jP$ by $\Delta_iM$. Both shifted factors are independent
of $i$, giving \eqref{eq:couple}. Sum over $0\le i,j<K$
and let $K\to\infty$ to get \eqref{eq:boundary}.
\end{proof}

For example, from seeds $f(\mathbf a,k)$ and $g(\mathbf b,k)$ form
\[
 P=f(\mathbf a+n\mathbf u+j\mathbf v,i+rn+sj),\qquad
 Q=g(\mathbf b+n\mathbf w,j+tn)
\]
with integral shift data. The directions $(\mathbf u,r)$ and
$(\mathbf v,s)$ supply $L$ and $M$, respectively, and $(\mathbf w,t)$
supplies $N$. If $L/P$, $M/P$ and $N/Q$ are rational, dividing each
term inside the differences on the right of \eqref{eq:couple} by $PQ$
gives rational certificates.

\section{Two Gauss seeds and a six-parameter identity}

Write $(x)_k=\prod_{j=0}^{k-1}(x+j)$, with $(x)_0=1$. For $n\ge1$ put
\[
 P_n(a,b)=\frac{(1+a)_{n-1}(1+b)_{n-1}(1)_{2n-1}}
 {(1)_{n-1}^2(1+a+b)_{2n-1}} .
\]
The beta integral gives
\[
 \frac{\Gamma(1+a+b)}{\Gamma(1+a)\Gamma(1+b)}
 \int_0^1 x^{n+a-1}(1-x)^{n+b-1}\,dx
 =\frac{2P_n(a,b)}{n\binom{2n}{n}}.
\]

\begin{theorem}[Six-parameter identity]\label{thm:six}
For six independent complex parameters $a,b,c,d,e,f$ near zero, let
\begin{equation}\label{eq:integral}
\begin{aligned}
 \mathcal U(a,b,c,d,e,f)
 &=\frac{\Gamma(1+a+b)\Gamma(1+c+d)\Gamma(1+e+f)}
 {\Gamma(1+a)\Gamma(1+b)\Gamma(1+c)\Gamma(1+d)\Gamma(1+e)\Gamma(1+f)}
 \\[-1pt]
 &\quad{}\times\int_{[0,1]^3}
 \frac{x^a(1-x)^b y^c(1-y)^d z^e(1-z)^f}
 {(1-xy)(1-(1-x)z)}\,dx\,dy\,dz .
\end{aligned}
\end{equation}
Then
\begingroup
\medmuskip=3mu \thickmuskip=4mu
\begin{equation}\label{eq:six}
 \mathcal U(a,b,c,d,e,f)
 =8\sum_{n=1}^{\infty}\frac{P_n(a,b)P_n(c,d)P_n(e,f)}
 {n^3\binom{2n}{n}^3}
 \bigl[Q_n(a,b,c,d,e,f)+Q_n(b,a,e,f,c,d)-1\bigr],
\end{equation}
\endgroup
where
\begin{equation}\label{eq:explicitQ}
\begin{aligned}
 Q_n(a,b,c,d,e,f)
 &={}\frac{(n+a)(n+b)(n+c)(n+e)}
 {(2n+a+b)(2n+b+d)(2n+c+d)(2n+e+f)}\\
 &\quad+\left[3n+a+b+d-1
 -\frac{(n+a)(n+d)(n+a+b-c)(3n+b+c+d)}
 {(2n+a+b)(2n+b+d)(2n+c+d)}\right]\\
 &\quad\times\Bigg[\frac1{2n+b+d-1}
 +\sum_{k=1}^{n-1}\frac{P_k(e,f)P_n(a+b-c,c+d-a)}
 {P_n(e,f)P_k(a+b-c,c+d-a)}\\
 &\hspace{25mm}\times\left(\frac1{2k+b+d-1}
 -\frac{k+e}{(2k+e+f)(k+c+d-a)}\right)\Bigg].
\end{aligned}
\end{equation}
The series converges locally uniformly and admits termwise Taylor
expansion at the origin.
\end{theorem}

The two copies of $Q_n$ come from the two axes in \eqref{eq:boundary}.
Reflection interchanges the axes, and their common corner accounts for
the term $-1$.

\subsection{Factoring the summand}
Throughout the proof let $n\ge1$ and write
\[
 (A,B,C,D,E,F)=(n+a,n+b,n+c,n+d,n+e,n+f).
\]
We start with real parameters near zero. Expanding the two denominators
in \eqref{eq:integral} gives a double sum of products of Euler beta
integrals. At step $n$ the product is
\begin{equation}\label{eq:beta}
 P(n,i,j)Q(n,j)=
 \B(A+i,B+j)\B(C+i,D)\B(E+j,F).
\end{equation}
Thus $S_1$ in Theorem~\ref{thm:coupling} is the integral in
\eqref{eq:integral} before normalization. Each increase of $n$
multiplies its integrand by $x(1-x)y(1-y)z(1-z)\le1/64$.

To factor \eqref{eq:beta}, observe that increasing $i$ multiplies
the product by
\[
 \frac{(A+i)(C+i)}{(A+B+i+j)(C+D+i)} .
\]
Set $u=A+B-C$ and $v=C+D-A$, so $u+v=B+D$.
Inserting $\B(u+j,v)$ in the numerator of $P$ and the denominator
of $Q$ gives two Gauss terms with the required product.
\begin{equation}\label{eq:split}
\begin{aligned}
 P(n,i,j)&=(B+D+j-1)\B(A+i,B+j)\B(C+i,D)\B(u+j,v),\\
 Q(n,j)&=\frac{\B(E+j,F)}{(B+D+j-1)\B(u+j,v)} .
\end{aligned}
\end{equation}

Both factors come from the Gauss seed \cite[\S 2]{Au}
\[
 \mathcal G(x,y;z;k)=
 \frac{\Gamma(z-x)\Gamma(z-y)\Gamma(x+k)\Gamma(y+k)}
 {\Gamma(x)\Gamma(y)\Gamma(z-x-y)\Gamma(1+k)\Gamma(z+k)} .
\]
Indeed, Euler's reflection formula gives
\begin{align*}
 \mathcal G(1-B-j,1-u-j;1+C+D-A-B-j;i+A+B+j-1)
 &=\frac{\sin(\pi B)\sin(\pi u)}{\pi^2}P,\\
 \mathcal G(v,1+E-u;1+E+F-u;j+u-1)
 &=\frac{\Gamma(1+E+F-B-D)}{\Gamma(1+E-u)\Gamma(F-v)}Q.
\end{align*}
The prefactors are independent of $n,i,j$. Using \eqref{eq:split}
also covers parameters where a prefactor vanishes. For the first seed
the shifts of $(x,y,z,k)$ in $n$ and $j$ are $(-1,-1,0,2)$ and
$(-1,-1,-1,1)$. For the second seed the shift in $n$ is $(1,0,1,1)$.

\subsection{Certificates and reflection}
The three certificates of \eqref{eq:three} are
\begin{equation}\label{eq:mates}
\begin{aligned}
 \frac LP&=\frac1{B+D+j-1}
 \left[A+B+i+j-1+\frac{Dv}{B+D+j}
 \left(1+\frac{(B+j)(u+j)}{(A+B+i+j)(C+D+i)}\right)\right],\\
 \frac MP&=\frac{C+D+i-1}{B+D+j-1},\qquad
 \frac NQ=1-\frac{(B+D+j-1)(E+j)}{v(E+F+j)} .
\end{aligned}
\end{equation}
To verify them, substitute \eqref{eq:split} into
\eqref{eq:three} and use $\B(x+1,y)=x\B(x,y)/(x+y)$.
For instance, dividing $\Delta_jP=\Delta_iM$ by $P$ gives
\[
 \frac{(B+j)(u+j)}{(B+D+j-1)(A+B+i+j)}-1
 =\frac{1}{B+D+j-1}
 \left[\frac{(A+i)(C+i)}{A+B+i+j}-(C+D+i-1)\right].
\]

A bar denotes the reflection
$(A,B,C,D,E,F;i,j)\mapsto(B,A,E,F,C,D;j,i)$.
It leaves $PQ$ unchanged. To turn the first boundary term in
\eqref{eq:couple} into the reflection of the second, put
\[
 Z_n(i,j)=(A+B+i+j-1)
 \left(\frac{E+j}{v(E+F+j)}+\frac{C+i}{(E+F-B)(C+D+i)}\right)
 -\frac{DF}{(C+D+i)(E+F+j)} .
\]
Then
\[
 LQ(n+1,j)-MN(n,j+1)=\overline{PN}-\Delta_j(Z_nPQ).
\]
To check this, divide by $PQ$, insert \eqref{eq:mates} and use
\[
 \frac{P(n,i,j+1)Q(n,j+1)}{P(n,i,j)Q(n,j)}
 =\frac{(B+j)(E+j)}{(A+B+i+j)(E+F+j)} .
\]
Theorem~\ref{thm:coupling} now gives
\begin{equation}\label{eq:corner}
 \Delta_n(PQ)=\Delta_i\overline{PN}+\Delta_j(PN)
 -\Delta_i\Delta_j(Z_nPQ).
\end{equation}

For fixed $n$ and $i\ge1$, bounding $1/(1-(1-x)z)$ by $1/x$
in the beta integral gives
\[
 \sum_{j\ge0}P(n,i,j)Q(n,j)
 \le\B(A+i-1,B)\B(C+i,D)\B(E,F)=O(i^{-B-D}).
\]
Reflection gives $O(j^{-A-F})$ on the other side. Relative to $PQ$,
the two terms inside the differences in \eqref{eq:couple} are
$O(1+i)$ and $O(1+j)$, respectively, by \eqref{eq:split}
and \eqref{eq:mates}. Thus both distant edges vanish. One may apply
the reflection at $i=0$ alone, where $Z_nPQ=O(j^{1-A-F})\to0$.
Hence the mixed difference contributes just the corner to
$S_n-S_{n+1}$.

\subsection{Summing the axes}
On the axis $j=0$ the first equation of \eqref{eq:three} gives
\begin{equation}\label{eq:axis}
 \sum_{i\ge0}P(k,i,0)=\sum_{n\ge k}L(n,0,0).
\end{equation}
Indeed, sum $\Delta_nP=\Delta_iL$ first in $i$ and then in $n$.
The endpoint in $i$ vanishes by \eqref{eq:mates}. The sum over $i$
is $O(k\,64^{-k})$ by \eqref{eq:beta} and $1/Q(k,0)=O(k)$.
Consequently the entire contribution of this axis is
\begin{equation}\label{eq:tails}
 \sum_{k\ge1}N(k,0)\sum_{i\ge0}P(k,i,0)
 =\sum_{n\ge1}L(n,0,0)\sum_{k=1}^n N(k,0).
\end{equation}
This reversal of summation produces the finite sum in
\eqref{eq:explicitQ}.

Write $R_n$ and $T_n$ for the first and second square brackets in
\eqref{eq:explicitQ}. Evaluating \eqref{eq:mates} at the corner gives
\begin{equation}\label{eq:rg}
\begin{aligned}
 R_n&=A+B-1+\frac{Dv}{B+D}
 \left(1+\frac{Bu}{(A+B)(C+D)}\right),\\
 L(n,0,0)&=R_n\B(A,B)\B(C,D)\B(u,v),\\
 N(n,0)&=\left(\frac1{B+D-1}-\frac{E}{v(E+F)}\right)
 \frac{\B(E,F)}{\B(u,v)} .
\end{aligned}
\end{equation}
The first line agrees with \eqref{eq:explicitQ} upon using $u+v=B+D$.
Since $u=n+a+b-c$ and $v=n+c+d-a$, taking the ratio of
$\B(E,F)/\B(u,v)$ at $k$ and at $n$ gives
\[
 \frac{\B(k+e,k+f)}{\B(k+a+b-c,k+c+d-a)}
 \frac{\B(u,v)}{\B(E,F)}
 =\frac{P_k(e,f)P_n(a+b-c,c+d-a)}
 {P_n(e,f)P_k(a+b-c,c+d-a)}.
\]
Dividing the $n$-th summand on the right of \eqref{eq:tails}
by the corner product gives
\begin{equation}\label{eq:T}
 \frac{L(n,0,0)\sum_{k=1}^{n}N(k,0)}{P(n,0,0)Q(n,0)}
 =R_n\left(T_n-\frac{E}{v(E+F)}\right).
\end{equation}
The subtracted term comes from $k=n$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:six}]
The corner supplies the missing term on each axis. Indeed,
with the sum taken over the original and reflected orders,
\[
 Z_n(0,0)=
 \sum_{\text{two axes}}\left[
 \frac{ABCE}{(A+B)(B+D)(C+D)(E+F)}+\frac{E R_n}{v(E+F)}
 \right]-1 .
\]
For a direct check, the bracket simplifies by \eqref{eq:rg} to
\[
 \frac{(A+B-1)E}{v(E+F)}
 +\frac{E}{(C+D)(E+F)}\left(D+\frac{AC}{A+B}\right).
\]
Adding the two copies of \eqref{eq:T} to $Z_n(0,0)$ therefore gives
$Q_n(a,b,c,d,e,f)+Q_n(b,a,e,f,c,d)-1$. The gamma factors in
\eqref{eq:integral} turn $P(n,0,0)Q(n,0)$ into
$8P_n(a,b)P_n(c,d)P_n(e,f)/(n^3\binom{2n}{n}^3)$.

Finally, $S_n=O(64^{-n})$. The beta ratio in \eqref{eq:rg} is bounded
above and away from zero by Stirling's formula, so $N(n,0)=O(n^{-2})$
and $L(n,0,0)=O(n\,64^{-n})$. These bounds justify
\eqref{eq:tails} and summation of \eqref{eq:corner} over $n\ge1$.
They hold locally uniformly for complex parameters near zero, using
real parts in the beta integral bounds. Analytic continuation and
termwise Taylor expansion now give the assertion.
\end{proof}

\section{Coefficients of the six-parameter identity}

We group the examples by their hypergeometric terms, as in Au \cite[\S\S 3--4]{Au}. For a monomial $M$ in $a,b,c,d,e,f$, let $[M]$ extract its
ordinary Taylor coefficient at the origin. Each unlisted variable
has exponent zero. Put $H_n^{(r)}=\sum_{k=1}^n k^{-r}$, $H_n=H_n^{(1)}$,
and $H_0^{(r)}=0$. On the series side all computations use
\begin{equation}\label{eq:logP}
 \log P_n(a,b)=\sum_{r\ge1}\frac{(-1)^{r-1}}r
 \big[(a^r+b^r)H_{n-1}^{(r)}-(a+b)^rH_{2n-1}^{(r)}\big].
\end{equation}

\subsection{The integral side}
There is a short way of computing the other side to any given degree.
Use the differential forms $X=dx/x$ and $Y=dx/(1-x)$.
For a word, let $Z$ denote its iterated integral with variables in
decreasing order. Thus
\[
 Z(X^{k_1-1}Y\cdots X^{k_r-1}Y)
 =\zeta(k_1,\ldots,k_r)
 =\sum_{m_1>\cdots>m_r\ge1}\frac1{m_1^{k_1}\cdots m_r^{k_r}},
 \qquad k_1\ge2 .
\]
Extend $Z$ linearly and expand inverses as geometric series in
noncommuting letters. The required formula is
\begin{equation}\label{eq:words}
\begin{aligned}
 \frac{\Gamma(1+a)\Gamma(1+b)}{\Gamma(1+a+b)}\,\mathcal U
 =Z\Big[&X(1+aX)^{-1}
 \big(1+(a+f)X+(e+f)Y\big)^{-1}\\
 &{}\cdot(X+Y)
 \big(1+(c+d)X+(b+d)Y\big)^{-1}Y(1+bY)^{-1}\Big].
\end{aligned}
\end{equation}
In particular, the coefficients of total degree $m$ in $\mathcal U$
are rational combinations of multiple zeta values of weight $m+3$.

To prove \eqref{eq:words}, substitute $y=(1-s)/(1-xs)$ and expand
the resulting power of $1-xs$ by the binomial theorem. This yields
\begingroup
\medmuskip=2mu \thickmuskip=3mu \thinmuskip=2mu
\[
 \frac{x\,\Gamma(1+c+d)}{\Gamma(1+c)\Gamma(1+d)}
 \int_0^1\frac{y^c(1-y)^d}{1-xy}\,dy
 =x(1-x)^d\sum_{k\ge0}\frac{(1+d)_k x^k}{k!(k+1+c+d)}
 =\int_0^x\left(\frac ux\right)^{c+d}
 \left(\frac{1-x}{1-u}\right)^d\frac{du}{1-u}.
\]
\endgroup
Apply the same formula to $z$ with $x$ replaced by $1-x$ and reflect
the new variable to $v$. On $0<u<x<v<1$ the measure is
$du\,dx\,dv/((1-u)x(1-x)v)$. The remaining factor has logarithm
\[
 -b\int_0^uY-\int_u^x\big((c+d)X+(b+d)Y\big)
 -\int_x^v\big((a+f)X+(e+f)Y\big)-a\int_v^1 X .
\]
Ordering the variables of each exponential gives the four geometric
series. The fixed positions $v,x,u$ contribute $X,X+Y,Y$.
All words start with $X$ and end with $Y$. The weight assertion follows
from the expansion of $\log\Gamma(1+x)$ and the product rule for
iterated integrals \cite{BBBL}.

\begin{example}[Inverse cubes of central binomial coefficients]\label{ex:origin}
The axis sum \eqref{eq:axis} at the origin gives Zeilberger's
identity \cite[Remark~6.1]{SunSeries}. The constant term of
\eqref{eq:six} gives the next series, attributed to Au in
\cite[Remark~17]{Sun}. The remaining series come from ordinary
Taylor coefficients of degrees one through five. Appendix~\ref{app:ordinary}
lists the combinations by equation number.

\smallskip\noindent\textit{Weights two and three.}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{21n-8}{n^3\binom{2n}{n}^3}
 =\frac{\pi^2}{6}, &&\label{eq:axiszero}\\
 &\sum_{n=1}^\infty\frac{1}{n^3\binom{2n}{n}^3}
 \bigl[(21n-8)(H_{2n-1}-H_{n-1})-\tfrac72\bigr]
 =\zeta(3). &&\label{eq:constant}
\end{flalign}
\textit{Weight four.}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{1}{n^3\binom{2n}{n}^3}
 \left[4(21n-8)H_{n-1}^{(2)}+\frac8n\right]
 =\frac{\pi^4}{90}, &&\label{eq:firstA}\\
 &\sum_{n=1}^\infty\frac{1}{n^3\binom{2n}{n}^3}
 \left[4(21n-8)H_{2n-1}^{(2)}+\frac{25}n\right]
 =\frac{\pi^4}{10}, &&\label{eq:firstB}\\
 &\sum_{n=1}^\infty\frac{1}{n^3\binom{2n}{n}^3}
 \left[4(21n-8)(H_{2n-1}-H_{n-1})^2-28(H_{2n-1}-H_{n-1})-\frac7n\right]
 =\frac{\pi^4}{45}. &&\label{eq:firstC}
\end{flalign}
\textit{Weight five.}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[(21n-8)H_{n-1}^{(3)}+\frac{1}{n^2}\right]
 =\frac{62}{7}\zeta(5)-\frac{16}{21}\pi^2\zeta(3), &&\label{eq:left}\\
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[(21n-8)\bigl(H_{2n-1}^{(3)}+2H_{n-1}^{(3)}\bigr)-\frac{27}{8n^2}\right]
 =-\frac92\zeta(5)+\frac12\pi^2\zeta(3), &&\label{eq:right}\\
 &\sum_{n=1}^{\infty}\frac{21n-8}{n^3\binom{2n}{n}^3}
 \left(H_{2n-1}^{(3)}+\frac{43}{8}H_{n-1}^{(3)}\right)
 =\frac{711}{28}\zeta(5)-\frac{29}{14}\pi^2\zeta(3), &&\label{eq:sun}\\
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[\left(2(21n-8)H_{n-1}^{(2)}+\frac4n\right)(H_{2n-1}-H_{n-1})
 -7H_{n-1}^{(2)}\right]
 =-\frac{46}{7}\zeta(5)+\frac{13}{21}\pi^2\zeta(3), &&\label{eq:prod}\\
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[(21n-8)\sum_{j=1}^{n-1}\frac{H_j^{(2)}}{j(2j+1)}
 +7H_{n-1}^{(2)}+\frac{3}{n^2}\right]
 =8\zeta(5)-\frac23\pi^2\zeta(3). &&\label{eq:nest}
\end{flalign}
\textit{Weight six.}
\begingroup
\medmuskip=1.5mu \thickmuskip=3mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[9(21n-8)H_{n-1}^{(4)}+\frac{25}{n^3}\right]
 =\frac{13\pi^6}{3780}, &&\label{eq:E}\\
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[27(21n-8)(H_{n-1}^{(2)})^2+\frac{108}{n}H_{n-1}^{(2)}+\frac{31}{n^3}\right]
 =\frac{\pi^6}{216}, &&\label{eq:AA}\\
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[108(21n-8)H_{n-1}^{(2)}H_{2n-1}^{(2)}
 +\frac1n\bigl(675H_{n-1}^{(2)}+216H_{2n-1}^{(2)}\bigr)-\frac{262}{n^3}\right]
 =-\frac{\pi^6}{378}, &&\label{eq:AB}\\
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[216(21n-8)\bigl((H_{2n-1}^{(2)})^2+H_{2n-1}^{(4)}\bigr)
 +\frac{2700}{n}H_{2n-1}^{(2)}-\frac{1645}{n^3}\right]
 =\frac{119\pi^6}{135}, &&\label{eq:BB}\\
 &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[\left(18(21n-8)H_{n-1}^{(3)}+\frac{18}{n^2}\right)(H_{2n-1}-H_{n-1})
 -63H_{n-1}^{(3)}-\frac{19}{n^3}\right]
 =-\frac{288}{7}\zeta(3)^2+\frac{82\pi^6}{1323}. &&\label{eq:hC}
\end{flalign}
\endgroup
\textit{Weight seven.}
\begin{flalign}
 &\begin{aligned}
   &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3} \Biggl[\left(18(21n-8)H_{n-1}^{(4)}+\frac{50}{n^3}\right)(H_{2n-1}-H_{n-1})\\
   &\qquad\qquad{}+12(21n-8)H_{n-1}^{(5)}-63H_{n-1}^{(4)}+\frac{25}{n^4}\Biggr] =2\pi^2\zeta(5)-\frac{21}{2}\zeta(7).
 \end{aligned} &&\label{eq:G}\\
 &\begin{aligned}
   &\sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3} \Biggl[8(21n-8)\left(4H_{n-1}^{(5)} -H_{n-1}^{(2)}\bigl(2H_{n-1}^{(3)}+H_{2n-1}^{(3)}\bigr)\right)\\
   &\qquad\qquad{}-\frac{16}{n}\bigl(2H_{n-1}^{(3)}+H_{2n-1}^{(3)}\bigr) +\frac{27}{n^2}H_{n-1}^{(2)}-\frac{2}{n^4}\Biggr] =-\frac{97}{2}\zeta(7)+\frac{16}{3}\pi^2\zeta(5) -\frac{\pi^4}{15}\zeta(3).
 \end{aligned} &&\label{eq:AD}
\end{flalign}
\textit{Weight eight.}
\begin{equation}\label{eq:I}
 \sum_{n=1}^{\infty}\frac{1}{n^3\binom{2n}{n}^3}
 \left[(21n-8)\bigl(17H_{n-1}^{(6)}-27H_{n-1}^{(2)}H_{n-1}^{(4)}\bigr)
 -\frac{54}{n}H_{n-1}^{(4)}-\frac{75}{n^3}H_{n-1}^{(2)}+\frac{15}{n^5}\right]
 =\frac{79\pi^8}{453600}.
\end{equation}
\end{example}

\begin{proof}
At the origin, \eqref{eq:split} and \eqref{eq:rg} give
\[
 P(1,i,0)=\frac1{(i+1)^2},\qquad
 L(n,0,0)=\frac{21n-8}{n^3\binom{2n}{n}^3}.
\]
Thus \eqref{eq:axis} gives \eqref{eq:axiszero}.
For the remaining identities expand the two sides of
Theorem~\ref{thm:six} by \eqref{eq:logP} and \eqref{eq:words}.
Appendix~\ref{app:ordinary} gives the coefficient calculation.
\end{proof}

Equations \eqref{eq:firstA}, \eqref{eq:left} and \eqref{eq:E}
give Sun's Conjectures 6.1(i), 6.2(i) and 6.3(i), respectively
\cite{SunSeries}. The $1/n^2$ terms cancel in $\tfrac{27}{8}$ times
\eqref{eq:left} plus \eqref{eq:right}. This gives \eqref{eq:sun},
Sun's Conjecture~18(i) \cite[equation~(43)]{Sun}.

\subsection{Dimensions of the coefficient spaces}\label{sec:ranks}
Let $V_m$ be the rational vector space spanned by the coefficient
sequences of total degree $m$ in the summand of \eqref{eq:six}.
We use Au's convention \cite{Au} of computing the dimension before
summing in $n$. For example, the six first derivatives span a space of
dimension three. Their sums are all multiples of $\zeta(4)$.

\begin{table}[ht]
\centering
\begin{tabular}{c|rrrrrrr}
\hline
$m$ & 0&1&2&3&4&5&6\\ \hline
Number of monomials &1&6&21&56&126&252&462\\
$\dim_{\mathbb Q}V_m$ &1&3&6&13&26&53&98\\ \hline
\end{tabular}
\caption{Coefficient sequences in the six-parameter series.}\label{tab:rank}
\end{table}

\pagebreak[3]
We describe a finite verification of Table~\ref{tab:rank}. For each
$m$ take directions $\mathbf d=(a,b,c,d,e,f)$ with nonnegative integer
entries adding to $m$, and extract $[t^m]$ in direction $t\mathbf d$.
These evaluations span the coefficient space by polynomial interpolation
on the simplex. Indeed, for $m>0$ one can eliminate the last coordinate
and use the basis $\prod_{j=1}^{5}\binom{d_j}{k_j}$ with
$\sum k_j\le m$, whose evaluation matrix is triangular with unit diagonal.
For $m=0$ the origin suffices.

For the upper bound expand every finite product in increasing order
of its indices $1\le i<2n$. A letter $(p,k)$ records the parity $p$ of
$i$ and a factor $i^{-k}$ with $k\ge1$. A word denotes the sum of the
corresponding products over strictly increasing indices with the prescribed
parities. Its weight $w$ is the sum of the $k$'s. To see which words
suffice, let $\mathbf d'=(a,b,c,d,a+b-c,c+d-a)$ and put
\[
 \phi_{2j-1}(\mathbf d,z)=
 \frac{1}{(1+(a+b)z)(1+(c+d)z)(1+(e+f)z)},\quad
 \phi_{2j}(\mathbf d,z)=\phi_{2j-1}(\mathbf d,z)\prod_{\nu=1}^6(1+2d_\nu z).
\]
Then $P_n(ta,tb)P_n(tc,td)P_n(te,tf)=\prod_{i<2n}\phi_i(\mathbf d,t/i)$.
If we include the factor $T_n$ from \eqref{eq:explicitQ}, the term at
position $j$ uses $\mathbf d$ before $j$ and $\mathbf d'$ after $j$. At $j$
the factor, with $z=t/j$, is
\[
 \frac{\phi_j(\mathbf d',z)}{j(1+(e+f)z)}\quad(j\text{ odd}),\qquad
 -\frac{(1+2ez)\phi_j(\mathbf d',z)}{j(1+(e+f)z)(1+2(c+d-a)z)}
 \quad(j\text{ even}).
\]
This follows by cancelling the four $P$ factors. The extra $1/j$
allows weight $m+1$. At that weight the multiplier of every word
is $(21n-8)/8$. At weights $w\le m$ it is $(2n)^{w-m}$, since
the first fraction in \eqref{eq:explicitQ} depends only on $t/(2n)$
and $R_n+1$ is $2n$ times a function of $t/(2n)$. We omit the common factor $8/(n^3\binom{2n}{n}^3)$.
The rank of the rational matrix with directions as rows and the
$3^{m+1}$ words of weight at most $m+1$ as columns is therefore
an upper bound for $\dim V_m$.

For the lower bound, if the matrix has rank $r$, take $r$ independent
rows and evaluate the corresponding sequences at $n=1,\ldots,r$
using \eqref{eq:explicitQ}. To update the finite sum, \eqref{eq:T} gives
\[
 T_1=\frac1{1+b+d},\qquad
 T_{n+1}=\frac1{B+D+1}
 +\frac{uv(E+F)(E+F+1)}{EF(B+D)(B+D+1)}
 \left(T_n-\frac{E}{v(E+F)}\right),
\]
with the shifted parameters of Section~2. In each column of Table~\ref{tab:rank}
the resulting square matrix has rank $r$ modulo $1009$.
All denominators are units at this prime. The accompanying script
\emph{coefficient\_ranks.py} performs both computations. This argument
does not require an independence theorem for finite harmonic sums.

\section{Other specializations of the Gauss pair}

\subsection{A half-integer shift}
\begin{example}[Ramanujan-type series]\label{ex:ram}
Shifting all six beta parameters from $1$ to $1/2$ gives
Ramanujan's series for $16/\pi$ (see also \cite[Example VII]{Au}).
Appendix~\ref{app:half} gives the regularization and the ordinary
Taylor coefficients for each formula. Here $G=\sum_{j\ge0}(-1)^j/(2j+1)^2$ is Catalan's constant.

\smallskip\noindent\textit{Constant and linear terms.}
\begin{flalign}
 &\sum_{n=0}^\infty\frac{(42n+5)\binom{2n}{n}^3}{4096^n}
 =\frac{16}{\pi}, &&\label{eq:ram0}\\
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \bigl[(42n+5)(H_{2n}-H_n)+7\bigr]=\frac{32\log 2}{\pi}. &&\label{eq:ram1}
\end{flalign}
\textit{Quadratic terms.}
\begin{flalign}
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \left[(42n+5)H_n^{(2)}+\frac{92}{2n+1}\right]
 =\frac{88\pi}{3}, &&\label{eq:ram2a}\\
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \left[(42n+5)H_{2n}^{(2)}+\frac{25}{2n+1}\right]
 =8\pi, &&\label{eq:ram2b}\\
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \left[(42n+5)\left(H_{2n}^{(2)}-\frac{H_n^{(2)}}4\right)
 +\frac2{2n+1}\right]=\frac{2\pi}{3}, &&\label{eq:ram2}\\
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \left[(42n+5)(H_{2n}-H_n)^2+14(H_{2n}-H_n)-\frac{7}{2n+1}\right] =\frac{64\log^2 2}{\pi}-\frac{16\pi}{3}. &&\label{eq:ram2c}
\end{flalign}
\textit{Cubic terms.}
\begingroup
\medmuskip=1.5mu \thickmuskip=3mu \thinmuskip=2mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \left[(42n+5)\bigl(8H_{2n}^{(3)}-H_n^{(3)}\bigr)+\frac{8}{(2n+1)^2}\right]
 =\frac{160\zeta(3)}{7\pi}, &&\label{eq:ram3a}\\
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \left[(42n+5)\bigl(17H_{2n}^{(3)}-2H_n^{(3)}\bigr)-\frac{27}{(2n+1)^2}\right]
 =\frac{240\zeta(3)}{\pi}-128G, &&\label{eq:ram3b}\\
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \Bigl[\bigl((42n+5)(H_{2n}-H_n)+7\bigr)
 (11H_{2n}^{(2)}-3H_n^{(2)})-\tfrac{H_{2n}-H_n}{2n+1}+\tfrac{37}{(2n+1)^2}\Bigr]
 =128G-\frac{208\zeta(3)}{\pi}, &&\label{eq:ram3c}\\
 &\begin{aligned}
   &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n} \Biggl[(42n+5)\bigl((H_{2n}-H_n)^3+9H_{2n}^{(3)}-H_n^{(3)}\bigr)+21(H_{2n}-H_n)^2\\
   &\qquad\qquad{}-\frac{21(H_{2n}-H_n)}{2n+1} -\frac{8}{(2n+1)^2}\Biggr] =\frac{128}{\pi}\bigl(\log^3 2+\zeta(3)\bigr)-32\pi\log 2,
 \end{aligned} &&\label{eq:ram3d}\\
 &\begin{aligned}
   &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n} \Biggl[(42n+5)(H_{2n}-H_n)^3+21(H_{2n}-H_n)^2 +\bigl((42n+5)(H_{2n}-H_n)+7\bigr)\\
   &\qquad\qquad{}\times\bigl(5H_{2n}^{(2)}-H_n^{(2)}\bigr)+\frac{12(H_{2n}-H_n)}{2n+1}-\frac{10}{(2n+1)^2}\Biggr] =\frac{128\log^3 2}{\pi}-\frac{32\pi\log 2}{3},
 \end{aligned} &&\label{eq:ram3e}\\
 &\begin{aligned}
   &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
   \Biggl[\bigl((42n+5)(H_{2n}-H_n)+7\bigr)
   \bigl(4H_{2n}^{(2)}-H_n^{(2)}\bigr)\\
   &\qquad\qquad{}-4(42n+5)\sum_{j=0}^{n-1}\frac{H_{2j}-H_j}{(2j+1)^2}
    +\frac{12}{(2n+1)^2}\Biggr]
   =\frac{32\zeta(3)}{\pi}.
 \end{aligned} &&\label{eq:ram3f}
\end{flalign}
\endgroup
\newpage
\noindent\textit{Quartic terms.}
\begin{flalign}
 &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 \left[9(42n+5)\left(H_{2n}^{(4)}-\frac{H_n^{(4)}}{16}\right)
 +\frac{25}{(2n+1)^3}\right]=\frac{5\pi^3}{6}, &&\label{eq:ram4p}\\
 &\begin{aligned}
   &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
   \Biggl[3(42n+5)\Bigl(3\bigl(H_{2n}^{(2)}-\tfrac14H_n^{(2)}\bigr)^2
    -H_{2n}^{(4)}+\tfrac1{16}H_n^{(4)}\Bigr)\\
   &\qquad\qquad{}+\frac{36}{2n+1}\bigl(H_{2n}^{(2)}-\tfrac14H_n^{(2)}\bigr)
    +\frac2{(2n+1)^3}\Biggr]
   =\frac{\pi^3}{12},
 \end{aligned} &&\label{eq:ram4}\\
 &\begin{aligned}
   &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
   \Biggl[(42n+5)\Bigl(\bigl(7H_{2n}^{(2)}-2H_n^{(2)}\bigr)^2
    -31H_{2n}^{(4)}+2H_n^{(4)}\Bigr)\\
   &\qquad\qquad{}-\frac{18}{2n+1}\bigl(7H_{2n}^{(2)}-2H_n^{(2)}\bigr)
    +\frac{18}{(2n+1)^3}\Biggr]
   =\frac{28\pi^3}{45},
 \end{aligned} &&\label{eq:ram4a}\\
 &\begin{aligned}
   &\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
   \Biggl[(42n+5)\Bigl(\bigl(19H_{2n}^{(2)}-5H_n^{(2)}\bigr)^2
    -271H_{2n}^{(4)}+17H_n^{(4)}\Bigr)\\
   &\qquad\qquad{}+\frac{30}{2n+1}\bigl(19H_{2n}^{(2)}-5H_n^{(2)}\bigr)
    -\frac{30}{(2n+1)^3}\Biggr]
   =-\frac{32\pi^3}{45}.
 \end{aligned} &&\label{eq:ram4b}
\end{flalign}
\end{example}

\begin{proof}
The three series \eqref{eq:ram0}, \eqref{eq:ram2} and \eqref{eq:ram4}
come from the following cosine deformation for $t$ near zero.
\begin{equation}\label{eq:ramgen}
 \sum_{n=0}^{\infty}\frac{\binom{2n}{n}^3}{4096^n}
 \prod_{j=1}^n\left(1-\frac{t^2}{(2j-1)^2}\right)^3
 \left(42n+5-\frac{6t^2}{2n+1}+\frac{t^4}{(2n+1)^3}\right)
 =\frac{16}{\pi}\cos\frac{\pi t}{2}.
\end{equation}
The quadratic identity \eqref{eq:ram2} also follows from
\eqref{eq:ram2a} and \eqref{eq:ram2b} by separating the odd indices.

In this section $A,B,C,D,E,F$ denote the initial beta parameters
at step one. Take $E=A+B-C$ and $F=C+D-A$.
Let $X,Y$ be independent beta variables of shapes $(A,B),(C,D)$.
For $B+D>1$, divide \eqref{eq:axis} at $k=1$ by
$\B(A,B)\B(C,D)\B(E,F)$. Its left side becomes
$(B+D-1)\mathbb E[1/(1-XY)]$.
To pass to $B+D=1$, use the beta moment identity
\[
 (B+D-1)\mathbb E[(XY)^i]-(A+B-C)\mathbb E[(1-X)(XY)^i]
 =-\Delta_i\left[(C+D+i-1)\mathbb E[(XY)^i]\right].
\]
The term inside the difference is $O(i^{1-B-D})$.
Summing in $i$ and using \eqref{eq:rg} gives
\begin{equation}\label{eq:reg}
 \sum_{n\ge0}R_{n+1}
 \frac{(A)_n(B)_n(C)_n(D)_n(E)_n(F)_n}
 {(A+B)_{2n}(C+D)_{2n}(E+F)_{2n}}
 = C+D-1+(A+B-C)\,\mathbb E\frac{1-X}{1-XY}.
\end{equation}
The integrand in the expectation is bounded by one and the series
converges locally uniformly. Thus \eqref{eq:reg} extends analytically
throughout the region of positive shapes.

Set $\alpha=(1-t)/2$, $\beta=(1+t)/2$ and take
$(A,B,C,D,E,F)=(\alpha,\beta,\beta,\alpha,\alpha,\beta)$.
The $Y$-average of $(1-XY)^{-1}$ is $(1-X)^{-\beta}$.
The right side of \eqref{eq:reg} is therefore
$\alpha\int_0^1 x^{\alpha-1}\,dx/\B(\alpha,\beta)=\cos(\pi t/2)/\pi$.
By \eqref{eq:rg},
\[
 16R_{n+1}=42n+5-\frac{6t^2}{2n+1}+\frac{t^4}{(2n+1)^3},\qquad
 \frac{(\alpha)_n^3(\beta)_n^3}{(1)_{2n}^3}
 =\frac{\binom{2n}{n}^3}{4096^n}
 \prod_{j=1}^n\left(1-\frac{t^2}{(2j-1)^2}\right)^3.
\]
This proves \eqref{eq:ramgen}. For the full set of series, keep
the six shifts independent and combine the two axes before taking
coefficients. Appendix~\ref{app:half} carries out this calculation.
\end{proof}

\newpage
\subsection{A shift by thirds}
\begin{example}[Inverse central binomial coefficients]\label{ex:thirds}
At the initial shapes
\[
 (A,B,C,D,E,F)=(\tfrac43,\tfrac23,\tfrac43,1,\tfrac23,1)
\]
each term on the right of \eqref{eq:axis} gives three consecutive
terms of the inverse binomial series after its first term.
Write $\chi_D(j)=(\frac Dj)$ for the Kronecker symbol.
Here $\chi_{-3}$ takes the values $0,1,-1$ on $0,1,2$ modulo three,
respectively, and $\chi_9=\chi_{-3}^2$.
We use
\[
 H_m^{(r)}(\chi)=\sum_{j=1}^m\frac{\chi(j)}{j^r},\qquad
 H_m(\chi)=H_m^{(1)}(\chi),\qquad
 L(s,\chi)=\sum_{j=1}^\infty\frac{\chi(j)}{j^s}\quad(s>1).
\]
Appendix~\ref{app:thirds} lists the ordinary Taylor coefficients
for each series.

\smallskip\noindent\textit{Constant and linear terms.}
\begin{flalign}
 &\sum_{n=1}^\infty \frac{1}{n\binom{2n}{n}}=\frac{\pi}{3\sqrt3}, &&\label{exinv:base}\\
 &\sum_{n=1}^\infty\frac{H_{2n-1}-H_{n-1}}{n\binom{2n}{n}}
 =\frac34 L(2,\chi_{-3}), &&\label{exinv:ordinary}\\
 &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
 \bigl[H_{2n-1}(\chi_9)+2H_{n-1}(\chi_9)-2H_{n-1}\bigr]
 =\frac{\pi\log 3}{3\sqrt3}, &&\label{exinv:principal}\\
 &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
 \bigl[H_{2n-1}(\chi_{-3})-2H_{n-1}(\chi_{-3})\bigr]
 =\frac{\pi^2}{27}. &&\label{exinv:character}
\end{flalign}
\textit{Quadratic terms.}
\begingroup
\medmuskip=2mu \thickmuskip=4mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{H_{n-1}^{(2)}}{n\binom{2n}{n}}
 =\frac{\pi^3}{162\sqrt3}, &&\label{exinv:second}\\
 &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
 \bigl[(H_{2n-1}-H_{n-1})^2+H_{2n-1}^{(2)}-H_{n-1}^{(2)}\bigr]
 =\frac{5\pi^3}{81\sqrt3}, &&\label{exinv:square}\\
 &\hbox{\medmuskip=1.25mu \thickmuskip=3mu \thinmuskip=1.5mu
   $\displaystyle \sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
   \Bigl[(H_{2n-1}-H_{n-1})(H_{2n-1}(\chi_{-3})-2H_{n-1}(\chi_{-3}))
   +H_{2n-1}^{(2)}(\chi_{-3})-H_{n-1}^{(2)}(\chi_{-3})\Bigr]
   =\tfrac{13}{18}\zeta(3),$} &&\label{exinv:zeta}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
   \Bigl[\bigl(H_{2n-1}(\chi_9)+2H_{n-1}(\chi_9)-2H_{n-1}\bigr)^2\\
   &\qquad\qquad{}+H_{2n-1}^{(2)}(\chi_9)+2H_{n-1}^{(2)}(\chi_9)-2H_{n-1}^{(2)}\Bigr]
   =\frac{\pi}{3\sqrt3}\left(\log^2 3+\frac{\pi^2}{9}\right),
 \end{aligned} &&\label{exinv:prsquare}\\
 &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
 \Bigl[\bigl(H_{2n-1}(\chi_{-3})-2H_{n-1}(\chi_{-3})\bigr)^2
 +H_{2n-1}^{(2)}(\chi_9)-2H_{n-1}^{(2)}(\chi_9)\Bigr]
 =\frac{5\pi^3}{81\sqrt3}, &&\label{exinv:charsquare}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}} \Bigl[\bigl(H_{2n-1}(\chi_9)+2H_{n-1}(\chi_9)-2H_{n-1}\bigr)\\
   &\qquad\qquad{}\times\bigl(H_{2n-1}(\chi_{-3})-2H_{n-1}(\chi_{-3})\bigr) +H_{2n-1}^{(2)}(\chi_{-3})\Bigr] =\frac{\pi}{3\sqrt3}L(2,\chi_{-3})+\frac{\pi^2\log 3}{27}.
 \end{aligned} &&\label{exinv:product}
\end{flalign}
\endgroup
\newpage
\noindent\textit{Cubic terms.}
\begingroup
\medmuskip=2mu \thickmuskip=4mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
   \Bigl[(H_{2n-1}-H_{n-1})^3
    +3(H_{2n-1}-H_{n-1})\bigl(H_{2n-1}^{(2)}-H_{n-1}^{(2)}\bigr)\\
   &\qquad\qquad{}+2\bigl(H_{2n-1}^{(3)}-H_{n-1}^{(3)}\bigr)\Bigr]
   =\frac{27}{8}L(4,\chi_{-3}),
 \end{aligned} &&\label{exinv:cube}\\
 &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
 \Bigl[H_{n-1}^{(2)}\bigl(H_{2n-1}(\chi_{-3})-2H_{n-1}(\chi_{-3})\bigr)
 +2H_{n-1}^{(3)}(\chi_{-3})\Bigr]
 =\frac{\pi^4}{1458}, &&\label{exinv:mixed}\\
 &\hbox{\medmuskip=1.25mu \thickmuskip=3mu \thinmuskip=1.5mu
   $\displaystyle \sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
   \Bigl[H_{n-1}^{(2)}\bigl(H_{2n-1}(\chi_9)+2H_{n-1}(\chi_9)-2H_{n-1}\bigr)
   +2H_{n-1}^{(3)}-2H_{n-1}^{(3)}(\chi_9)\Bigr]
   =\frac{\pi^3\log 3+4\pi\zeta(3)}{162\sqrt3},$} &&\label{exinv:prmixed}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac1{n\binom{2n}{n}} \Bigl[\bigl(H_{2n-1}(\chi_9)+2H_{n-1}(\chi_9)-2H_{n-1}\bigr)^3\\
   &\qquad\qquad{}+3\bigl(H_{2n-1}(\chi_9)+2H_{n-1}(\chi_9)-2H_{n-1}\bigr) \bigl(H_{2n-1}^{(2)}(\chi_9)+2H_{n-1}^{(2)}(\chi_9)-2H_{n-1}^{(2)}\bigr)\\
   &\qquad\qquad{}+2H_{2n-1}^{(3)}(\chi_9)+4H_{n-1}^{(3)}(\chi_9)-4H_{n-1}^{(3)}\Bigr] =\frac{\pi}{3\sqrt3} \left(\log^3 3+\frac{\pi^2\log 3}{3}+\frac{16}{9}\zeta(3)\right),
 \end{aligned} &&\label{exinv:prcube}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac1{n\binom{2n}{n}} \biggl[\bigl(H_{2n-1}(\chi_{-3})-2H_{n-1}(\chi_{-3})\bigr)\Bigl(\bigl(H_{2n-1}(\chi_9)+2H_{n-1}(\chi_9)-2H_{n-1}\bigr)^2\\
   &\qquad{}+H_{2n-1}^{(2)}(\chi_9)+2H_{n-1}^{(2)}(\chi_9)-2H_{n-1}^{(2)}\Bigr)+2H_{2n-1}^{(2)}(\chi_{-3}) \bigl(H_{2n-1}(\chi_9)+2H_{n-1}(\chi_9)-2H_{n-1}\bigr)\\
   &\qquad{}+2H_{2n-1}^{(3)}(\chi_{-3})\biggr]=\frac{\pi^2\log^2 3}{27}+\frac{11\pi^4}{729} +\frac{2\pi\log 3}{3\sqrt3}L(2,\chi_{-3}).
 \end{aligned} &&\label{exinv:double}
\end{flalign}
\endgroup
\textit{Quartic terms.}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
 \bigl[(H_{n-1}^{(2)})^2-H_{n-1}^{(4)}\bigr]
 =\frac{\pi^5}{14580\sqrt3}, &&\label{exinv:fourth}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac1{n\binom{2n}{n}} \Bigl[(H_{2n-1}-H_{n-1})^4 +6(H_{2n-1}-H_{n-1})^2\bigl(H_{2n-1}^{(2)}-H_{n-1}^{(2)}\bigr)+3\bigl(H_{2n-1}^{(2)}-H_{n-1}^{(2)}\bigr)^2\\
   &\qquad\qquad{}+8(H_{2n-1}-H_{n-1})\bigl(H_{2n-1}^{(3)}-H_{n-1}^{(3)}\bigr) +6\bigl(H_{2n-1}^{(4)}-H_{n-1}^{(4)}\bigr)\Bigr] =\frac{17\pi^5}{243\sqrt3}.
 \end{aligned} &&\label{exinv:power}
\end{flalign}
\end{example}
\begin{proof}
Setting $x=y=0$ in \eqref{eq:thirdprod} and \eqref{eq:thirdgamma}
gives the generating function
\begin{equation}\label{exinv:thirds}
 \sum_{n=1}^{\infty}\frac{1}{n\binom{2n}{n}}\,
 \prod_{j=1}^{n-1}
 \left[\left(1-\frac{z\chi_{-3}(j)}j\right)^2-\frac{h^2}{j^2}\right]
 \prod_{j=1}^{2n-1}\frac{j}{j-z\chi_{-3}(j)}
 =\frac{\sin(\pi h/3)}{2h\sin(\pi(1-z)/3)} .
\end{equation}
The quotient at $h=0$ is taken by continuity. The quadratic term
in $h$ relative to the product at $h=0$ is
$-h^2\sum_{j<n}(j-z\chi_{-3}(j))^{-2}$. This explains the term
$2H_{n-1}^{(3)}(\chi_{-3})$ in \eqref{exinv:mixed}.
The two evaluations in Appendix~\ref{app:thirds} give all the series
by ordinary Taylor expansion.
\end{proof}

\newpage
\subsection{Reflection at a second shift by thirds}
\begin{example}[An extra factor of $1/n$]\label{ex:reflected}
In \eqref{eq:axis} take the initial shapes
\[
 (A,B,C,D,E,F)=\tfrac13(4+s-t,3+s+t,5+s+t,3+s-t,2+s-t,4+s+t).
\]
Group the summands in threes as in Example~\ref{ex:thirds}.
With the normalization in \eqref{ref:V}, only the factor $n+s+t$
changes under $t\mapsto-t$. Taking the difference and dividing by
$2t$ removes this factor. Appendix~\ref{app:reflected} introduces
two further shifts for the character sums and gives the coefficient
combinations.

\smallskip\noindent\textit{Constant and linear terms.}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
 =\frac{\pi^2}{18}, &&\label{ref:base}\\
 &\sum_{n=1}^\infty\frac{H_{2n}-H_{n-1}}{n^2\binom{2n}{n}}
 =\frac23\zeta(3), &&\label{ref:s}\\
 &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
 \Bigl[H_{2n}(\chi_9)-H_{n-1}(\chi_9)-nH_{n-1}^{(2)}(\chi_{-3})\Bigr]
 =\frac{26}{27}\zeta(3)-\frac{\pi}{3\sqrt3}L(2,\chi_{-3}), &&\label{ref:y}\\
 &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
 \Bigl[H_{2n}(\chi_{-3})+H_{n-1}(\chi_{-3})
 -3nH_{n-1}^{(2)}(\chi_9)+2nH_{n-1}^{(2)}\Bigr]
 =\frac{\pi^3}{81\sqrt3}. &&\label{ref:z}
\end{flalign}
\textit{Quadratic terms.}
\begingroup
\medmuskip=2.5mu \thickmuskip=4mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{H_{n-1}^{(2)}}{n^2\binom{2n}{n}}
 =\frac{\pi^4}{1944}, &&\label{ref:tt}\\
 &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
 \Bigl[2(H_{2n}-H_{n-1})^2+2H_{2n}^{(2)}-H_{n-1}^{(2)}\Bigr]
 =\frac{41\pi^4}{1080}, &&\label{ref:ss}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
   \Bigl[\bigl(H_{2n}(\chi_9)-H_{n-1}(\chi_9)\bigr)^2
   +H_{2n}^{(2)}(\chi_9)-H_{n-1}^{(2)}(\chi_9)\\
   &\qquad\qquad{}+
   \bigl(\chi_9(n)-\chi_{-3}(n)-2n(H_{2n}(\chi_9)-H_{n-1}(\chi_9))\bigr)
    H_{n-1}^{(2)}(\chi_{-3})\\
   &\qquad\qquad{}-2nH_{n-1}^{(3)}(\chi_{-3})\Bigr]
   =\frac{16\pi^4}{729}-L(2,\chi_{-3})^2,
 \end{aligned} &&\label{ref:yy}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
    \Bigl[\bigl(H_{2n}(\chi_{-3})+H_{n-1}(\chi_{-3})\bigr)^2
    +H_{2n}^{(2)}(\chi_9)+H_{n-1}^{(2)}(\chi_9)-2H_{n-1}^{(2)}\\
   &\qquad\qquad{}+
   \bigl(2-3\chi_9(n)-\chi_{-3}(n)-2n(H_{2n}(\chi_{-3})+H_{n-1}(\chi_{-3}))\bigr)\\
   &\qquad\qquad{}\times\bigl(3H_{n-1}^{(2)}(\chi_9)-2H_{n-1}^{(2)}\bigr)
   +2nH_{n-1}^{(3)}(\chi_{-3})\Bigr]=\frac{23\pi^4}{2916},
 \end{aligned} &&\label{ref:zz}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
    \Biggl[\bigl(H_{2n}(\chi_9)-H_{n-1}(\chi_9)\bigr)
    \bigl(H_{2n}(\chi_{-3})+H_{n-1}(\chi_{-3})\bigr)
    +H_{2n}^{(2)}(\chi_{-3})\\
   &\qquad\qquad{}+\left(\frac{\chi_9(n)-\chi_{-3}(n)}{2}
    -n\bigl(H_{2n}(\chi_9)-H_{n-1}(\chi_9)\bigr)\right)
    \bigl(3H_{n-1}^{(2)}(\chi_9)-2H_{n-1}^{(2)}\bigr)\\
   &\qquad\qquad{}+\left(1-\frac{3\chi_9(n)+\chi_{-3}(n)}{2}
    -n\bigl(H_{2n}(\chi_{-3})+H_{n-1}(\chi_{-3})\bigr)\right)
    H_{n-1}^{(2)}(\chi_{-3})\Biggr]\\
   &\qquad{}=L(4,\chi_{-3})-\frac{\pi^2}{27}L(2,\chi_{-3}).
 \end{aligned} &&\label{ref:yz}
\end{flalign}
\endgroup
\newpage
\noindent\textit{Cubic terms.}
\begingroup
\medmuskip=2.5mu \thickmuskip=4mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
 \Bigl[(H_{2n}-H_{n-1})H_{n-1}^{(2)}+H_{n-1}^{(3)}\Bigr]
 =\frac{\pi^2}{18}\zeta(3)-\frac{29}{54}\zeta(5), &&\label{ref:stt}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
    \Bigl[H_{n-1}^{(2)}\bigl(H_{2n}(\chi_9)-H_{n-1}(\chi_9)
    -nH_{n-1}^{(2)}(\chi_{-3})\bigr)
    +H_{n-1}^{(3)}(\chi_9)+nH_{n-1}^{(4)}(\chi_{-3})\Bigr]\\
   &\qquad{}=\frac{\pi}{3\sqrt3}L(4,\chi_{-3})
    -\frac{\pi^3}{162\sqrt3}L(2,\chi_{-3})
    +\frac{13\pi^2}{243}\zeta(3)-\frac{242}{243}\zeta(5),
 \end{aligned} &&\label{ref:ytt}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
    \Bigl[H_{n-1}^{(2)}\bigl(H_{2n}(\chi_{-3})+H_{n-1}(\chi_{-3})
    -3nH_{n-1}^{(2)}(\chi_9)+2nH_{n-1}^{(2)}\bigr)\\
   &\qquad\qquad{}-H_{n-1}^{(3)}(\chi_{-3})
    +3nH_{n-1}^{(4)}(\chi_9)-2nH_{n-1}^{(4)}\Bigr]
    =\frac{\pi^5}{7290\sqrt3}.
 \end{aligned} &&\label{ref:ztt}
\end{flalign}
\endgroup
\textit{Terms of degrees four, five and six.}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
 \Bigl[(H_{n-1}^{(2)})^2-H_{n-1}^{(4)}\Bigr]
 =\frac{\pi^6}{262440}, &&\label{ref:four}\\
 &\begin{aligned}
   &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
    \Bigl[(H_{2n}-H_{n-1})\bigl((H_{n-1}^{(2)})^2-H_{n-1}^{(4)}\bigr)
    +2H_{n-1}^{(2)}H_{n-1}^{(3)}-2H_{n-1}^{(5)}\Bigr]\\
   &\qquad{}=\frac{659}{648}\zeta(7)-\frac{\pi^2}{9}\zeta(5)
    +\frac{\pi^4}{972}\zeta(3),
 \end{aligned} &&\label{ref:sfour}\\
 &\sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
 \Bigl[(H_{n-1}^{(2)})^3-3H_{n-1}^{(2)}H_{n-1}^{(4)}+2H_{n-1}^{(6)}\Bigr]
 =\frac{\pi^8}{44089920}. &&\label{ref:six}
\end{flalign}
\end{example}

\begin{proof}
The reflected difference in Appendix~\ref{app:reflected} gives the
following generating function for the ordinary harmonic numbers.
For $\theta=\pi/3$ and $s,t$ near zero we have
\begin{equation}\label{ref:integral}
 \sum_{n=1}^\infty\frac{1}{n^2\binom{2n}{n}}
 \prod_{j=1}^{n-1}\left[\left(1+\frac sj\right)^2-\frac{t^2}{j^2}\right]
 \prod_{j=1}^{2n}\frac{j}{j+2s}
 =\int_0^\theta\frac{\sin(t(\theta-u))}{t}
 \left(2\sin\frac u2\right)^{2s}du .
\end{equation}
The quotient at $t=0$ is interpreted by continuity. Denote the
integral by $I_s(t)$. For $f_v(u)=(2\sin(u/2))^{2v}$, we have
\[
 f_v''=2v(2v-1)f_{v-1}-v^2 f_v .
\]
Set $v=s+1$ and integrate twice by parts. Since $f_v(\theta)=1$
and $f_v(0)=f_v'(0)=0$, we obtain
\[
 (2s+1)(2s+2)I_s(t)=1+\bigl((s+1)^2-t^2\bigr)I_{s+1}(t).
\]
Iteration gives $(1+s+t)_{n-1}(1+s-t)_{n-1}/(1+2s)_{2n}$
as the $n$th term, exactly the summand in \eqref{ref:integral}.
The remainder tends to zero since $I_{s+k}(t)$ stays bounded and
the successive multipliers tend to $1/4$.

At $s=0$ the integral is $(1-\cos(\pi t/3))/t^2$. Its first four
even coefficients give \eqref{ref:base}, \eqref{ref:tt},
\eqref{ref:four} and \eqref{ref:six}. Appendix~\ref{app:reflected}
evaluates the remaining coefficients by Fourier series and a gamma
quotient.
\end{proof}

\newpage
\subsection{An alternating shift}
\begin{example}[Ap\'ery-type series]\label{ex:apery}
Two adjacent choices of the last pair of parameters in
\eqref{eq:integral} cancel the factor $1-(1-x)z$. We then increase
the first exponent by one and the fourth by two at each step.
At the origin the multiplier in the recurrence is
$-\binom{2n-2}{n-1}/\binom{2n}{n}$, which gives the alternating sign.
Appendix~\ref{app:apery} gives the coefficient combinations.

\smallskip\noindent\textit{Weights two and three.}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left(5+\frac{2}{2n-1}\right)
 =\frac{\pi^2}{3}, &&\label{ap:two}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 =\frac25\zeta(3), &&\label{ap:three}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left(5+\frac{2}{2n-1}\right)H_{2n-1}
 =\frac{13}{5}\zeta(3), &&\label{ap:odd}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left[\frac{20n}{(2n-1)^2}-5\left(5+\frac{2}{2n-1}\right)H_{n-1}\right]
 =9\zeta(3). &&\label{ap:single}
\end{flalign}
\textit{Weight four.}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left[\frac{4}{n^2}-\left(5+\frac{2}{2n-1}\right)H_{n-1}^{(2)}\right]
 =\frac{\pi^4}{45}, &&\label{ap:second}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left(5H_{2n}+\frac6n\right)
 =\frac{\pi^4}{15}, &&\label{ap:even}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left(10H_{n-1}+\frac7n\right)
 =\frac{\pi^4}{30}, &&\label{ap:first}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left[4\left(5+\frac{2}{2n-1}\right)H_{2n-1}^{(2)}-\frac{13}{n^2}\right]
 =\frac{\pi^4}{15}, &&\label{ap:oddsecond}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left[20\left(5+\frac{2}{2n-1}\right)H_{2n-1}^2-\frac{23}{n^2}\right]
 =\frac{7\pi^4}{15}. &&\label{ap:oddsquare}
\end{flalign}
\textit{Weight five.}
\begingroup
\medmuskip=2.5mu \thickmuskip=4mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left(\frac{4}{n^2}-5H_{n-1}^{(2)}\right)
 =2\zeta(5), &&\label{ap:five}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left(10H_{n-1}^2+\frac{14}{n}H_{n-1}+\frac9{n^2}\right)
 =4\zeta(5), &&\label{ap:square}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left[5\bigl(H_{2n}^2+H_{2n}^{(2)}\bigr)+\frac{12}{n}H_{2n}
 +\frac{16}{n^2}\right]
 =24\zeta(5), &&\label{ap:evensquare}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left[\frac{20}{n}H_{2n-1}^{(2)}-8\left(5+\frac{2}{2n-1}\right)
 H_{n-1}^{(3)}-\frac{11}{n^3}\right]
 =36\zeta(5)-\frac{8\pi^2}{3}\zeta(3). &&\label{ap:depth}
\end{flalign}
\endgroup
\newpage
\noindent\textit{Weight six.}
\begingroup
\medmuskip=2mu \thickmuskip=3mu \thinmuskip=2mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left[\frac8{n^4}-\frac8{n^2}H_{n-1}^{(2)}
 +\left(5+\frac2{2n-1}\right)
 \bigl((H_{n-1}^{(2)})^2-H_{n-1}^{(4)}\bigr)\right]
 =\frac{4\pi^6}{945}, &&\label{ap:six}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left[5\bigl(H_{2n}^3+3H_{2n}H_{2n}^{(2)}+2H_{2n}^{(3)}\bigr)
 +\frac{18}n\bigl(H_{2n}^2+H_{2n}^{(2)}\bigr)
 +\frac{48}{n^2}H_{2n}+\frac{60}{n^3}\right]
 =\frac{8\pi^6}{63}, &&\label{ap:cube}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left[\left(\frac4{n^2}-5H_{n-1}^{(2)}\right)H_{2n}
 +\frac{14}{n^3}-\frac6n H_{n-1}^{(2)}\right]
 =\frac{2\pi^6}{189}. &&\label{ap:mixsix}
\end{flalign}
\textit{Weights seven and eight.}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left[\frac8{n^4}-\frac8{n^2}H_{n-1}^{(2)}
 +5\bigl((H_{n-1}^{(2)})^2-H_{n-1}^{(4)}\bigr)\right]
 =4\zeta(7), &&\label{ap:seven}\\
 &\hbox{\medmuskip=1.25mu \thickmuskip=3mu \thinmuskip=1.5mu
   $\displaystyle \sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}} \biggl[\left(\frac4{n^2}-5H_{n-1}^{(2)}\right) \bigl(H_{2n}^2+H_{2n}^{(2)}\bigr)
   + \left(\frac{28}{n^3}-\frac{12}nH_{n-1}^{(2)}\right)H_{2n}
   +\frac{64}{n^4}-\frac{16}{n^2}H_{n-1}^{(2)}\biggr]
   =60\zeta(7),$} &&\label{ap:mixseven}\\
 &\begin{aligned}
   &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
   \Biggl[\frac{24}{n^6}-\frac{24}{n^4}H_{n-1}^{(2)}
   +\frac{12}{n^2}\bigl((H_{n-1}^{(2)})^2-H_{n-1}^{(4)}\bigr)\\
   &\qquad\qquad{}-\left(5+\frac2{2n-1}\right)
   \bigl((H_{n-1}^{(2)})^3-3H_{n-1}^{(2)}H_{n-1}^{(4)}
    +2H_{n-1}^{(6)}\bigr)\Biggr]=\frac{2\pi^8}{1575},
 \end{aligned} &&\label{ap:eight}\\
 &\begin{aligned}
   &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
   \Biggl[\left(\frac8{n^4}-\frac8{n^2}H_{n-1}^{(2)}
   +5\bigl((H_{n-1}^{(2)})^2-H_{n-1}^{(4)}\bigr)\right)H_{2n}\\
   &\qquad\qquad{}+\frac{44}{n^5}-\frac{28}{n^3}H_{n-1}^{(2)}
   +\frac6n\bigl((H_{n-1}^{(2)})^2-H_{n-1}^{(4)}\bigr)\Biggr]
   =\frac{2\pi^8}{675}.
 \end{aligned} &&\label{ap:mixeight}
\end{flalign}
\endgroup
\end{example}

\begin{proof}
We first explain the factor $5$ in \eqref{ap:three}.
With $\mathcal U$ as in \eqref{eq:integral}, put
\[
 \mathcal A(a,b,c,d)=\mathcal U(a,b,c,d,0,1)
 +\frac{1+a}{1+a+b}\mathcal U(1+a,b,c,d,1,0).
\]
The gamma factors leave $(1-z)+xz$ in the numerator, so the
$z$-integral drops out. Expanding $1/(1-xy)$ gives
\begin{equation}\label{ap:A}
 \mathcal A(a,b,c,d)=\sum_{k=1}^\infty
 \frac{(1+a)_{k-1}(1+c)_{k-1}}{(1+a+b)_k(1+c+d)_k}.
\end{equation}
Take the difference at $a=t-x$ and $a=t+x$, with $c=t$ and $b=d=0$.
By \eqref{ap:series}, for $x,t$ near zero we obtain
\begin{equation}\label{ap:S}
\begin{aligned}
 \mathcal S(x,t)
 &=\frac{\mathcal A(t-x,0,t,0)-\mathcal A(t+x,0,t,0)}{2x}
 =\sum_{k=1}^\infty\frac{1}{(k+t)((k+t)^2-x^2)}\\
 &=\frac12\sum_{n=1}^\infty\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}
 \left(1+\frac{2n(2n+t)}{(n+t)^2-x^2}\right)
 \prod_{j=1}^{n-1}\left(1-\frac{x^2}{j^2}\right)
 \prod_{j=1}^{2n}\frac{j}{j+t}.
\end{aligned}
\end{equation}
The quotient at $x=0$ is interpreted by continuity.
At $x=t=0$ the two terms in parentheses give $1+4=5$.
At $t=0$ we recover Koecher's identity \cite[(2)]{HP}.
The final product in \eqref{ap:S} accounts for the harmonic
numbers with index $2n$. The other coefficients follow from
the four-parameter expansion in Appendix~\ref{app:apery}.
\end{proof}

\newpage
\subsection{A variable endpoint}
\begin{example}[The golden ratio]\label{ex:golden}
Let $\varphi=(1+\sqrt5)/2$. In the integral of Example~\ref{ex:apery}
we now stop the $y$-integration at $\varphi^{-1}$. This endpoint
is determined by $y/\sqrt{1-y}=1$. Reflection in $x$ gives two
families of sums, one from half-integer beta parameters and the
other from integer parameters. We use
\[
 H_{2n}^{(r)}(\chi_4)=\sum_{j=1}^n\frac1{(2j-1)^r}
 =H_{2n}^{(r)}-2^{-r}H_n^{(r)} .
\]
Appendix~\ref{app:golden} gives the coefficient combinations.

\smallskip\noindent\textit{Half-integer parameters.}
\begingroup
\medmuskip=2.5mu \thickmuskip=4mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=0}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)}
 =2\log\varphi, &&\label{gold:one}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)}
 (H_{2n}-H_n)
 =4\log2\log\varphi-3\log^2\varphi-\frac{\pi^2}{15}, &&\label{gold:p}\\
 &\sum_{n=0}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)^2}
 =\frac{\pi^2}{10}, &&\label{gold:q}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)}
 H_{2n}^{(2)}(\chi_4)=-\frac{\log^3\varphi}{3}, &&\label{gold:t}\\
 &\sum_{n=0}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)^3}
 =\operatorname{Li}_3(\varphi^{-1})+\frac{\pi^2}{10}\log\varphi
 -\frac{\zeta(3)}{10}-\frac13\log^3\varphi, &&\label{gold:qq}\\
 &\sum_{n=0}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)^2}
 \left(H_{2n}-H_n-\frac{2}{2n+1}\right)
 =\frac{\pi^2}{5}\log2-\frac{14}{5}\zeta(3). &&\label{gold:pq}
\end{flalign}
\textit{Weights four to seven.}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)^2}
    H_{2n}^{(2)}(\chi_4)
   =\frac14\operatorname{Li}_4(\varphi^{-2})-\frac{\pi^4}{360}
   +\frac25\zeta(3)\log\varphi-\frac{\pi^2}{30}\log^2\varphi
   +\frac1{12}\log^4\varphi, &&\label{gold:qt}\\
 &\sum_{n=0}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)^2}
 \left[\frac4{(2n+1)^2}-5H_{2n}^{(2)}(\chi_4)\right]
 =\frac{\pi^4}{24}, &&\label{gold:pi4}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)}
 \left[\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^2-H_{2n}^{(4)}(\chi_4)\right]
 =\frac{\log^5\varphi}{30}, &&\label{gold:t4}\\
 &\sum_{n=0}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)^2}
   \Biggl[\frac8{(2n+1)^4}-\frac{8H_{2n}^{(2)}(\chi_4)}{(2n+1)^2}
   +5\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^2
    -5H_{2n}^{(4)}(\chi_4)\Biggr]=\frac{\pi^6}{120}, &&\label{gold:pi6}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)}
    \Bigl[\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^3
    -3H_{2n}^{(2)}(\chi_4)H_{2n}^{(4)}(\chi_4)
   +2H_{2n}^{(6)}(\chi_4)\Bigr]
    =-\frac{\log^7\varphi}{420}. &&\label{gold:t6}
\end{flalign}
\endgroup

\newpage
\noindent\textit{Differentiation at the endpoint.}
\begingroup
\medmuskip=2.5mu \thickmuskip=4mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n}(H_{2n}-H_n)
 =\frac{2}{\sqrt5}(2\log2-3\log\varphi), &&\label{gold:dp}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n}
 H_{2n}^{(2)}(\chi_4)=-\frac{\log^2\varphi}{\sqrt5}, &&\label{gold:dt}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n}
 \left[\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^2-H_{2n}^{(4)}(\chi_4)\right]
 =\frac{\log^4\varphi}{6\sqrt5}, &&\label{gold:dt4}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n}
    \Bigl[\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^3
    -3H_{2n}^{(2)}(\chi_4)H_{2n}^{(4)}(\chi_4)
   +2H_{2n}^{(6)}(\chi_4)\Bigr]
    =-\frac{\log^6\varphi}{60\sqrt5}. &&\label{gold:dt6}
\end{flalign}
\textit{Integer parameters.}
\medmuskip=1.5mu \thickmuskip=3mu \thinmuskip=1.5mu
\begin{flalign}
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 =2\log^2\varphi, &&\label{gold:i}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}H_{n-1}^{(2)}
 =-\frac23\log^4\varphi, &&\label{gold:it}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left[\bigl(H_{n-1}^{(2)}\bigr)^2-H_{n-1}^{(4)}\right]
 =\frac8{45}\log^6\varphi, &&\label{gold:it4}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n\binom{2n}{n}}
 =\frac{2}{\sqrt5}\log\varphi, &&\label{gold:di}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n\binom{2n}{n}}H_{n-1}^{(2)}
 =-\frac4{3\sqrt5}\log^3\varphi, &&\label{gold:dit}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n\binom{2n}{n}}
 \left[\bigl(H_{n-1}^{(2)}\bigr)^2-H_{n-1}^{(4)}\right]
 =\frac8{15\sqrt5}\log^5\varphi, &&\label{gold:dit4}\\
 &\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^3\binom{2n}{n}}H_{n-1}^{(2)}
  =2\operatorname{Li}_5(\varphi^{-2}) +4\log\varphi\operatorname{Li}_4(\varphi^{-2})
  -2\zeta(5)+\tfrac{16}{45}\log^2\varphi(9\zeta(3)-\pi^2\log\varphi+3\log^3\varphi). &&\label{gold:iqt}
\end{flalign}
\endgroup

\noindent\textit{Polylogarithms of weight six.}
\begingroup
\medmuskip=2mu \thickmuskip=3mu \thinmuskip=2mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\begin{aligned}
  &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)^2}
   \left(\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^2-H_{2n}^{(4)}(\chi_4)\right)=-\frac18\operatorname{Li}_6(\varphi^{-2})
   -\frac14\operatorname{Li}_5(\varphi^{-2})\log\varphi\\
  &\qquad{}-\frac14\operatorname{Li}_4(\varphi^{-2})\log^2\varphi
   +\frac{\pi^6}{7560}
   -\frac{2\zeta(3)}{15}\log^3\varphi
   +\frac{\pi^2}{60}\log^4\varphi
   -\frac1{18}\log^6\varphi,
 \end{aligned} &&\label{gold:li6a}\\
 &\begin{aligned}
  &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)}
   \left(H_{2n}^{(2)}(\chi_4)H_{2n}^{(3)}(\chi_4)-H_{2n}^{(5)}(\chi_4)\right)=-\frac{15}{16}\operatorname{Li}_6(\varphi^{-2})
   -\frac78\operatorname{Li}_5(\varphi^{-2})\log\varphi\\
  &\quad{}-\frac38\operatorname{Li}_4(\varphi^{-2})\log^2\varphi
   +\frac{\pi^6}{1008}
   -\zeta(5)\log\varphi
   +\frac{\pi^4}{180}\log^2\varphi
   -\frac{7\zeta(3)}{30}\log^3\varphi
   +\frac{13\pi^2}{720}\log^4\varphi
   -\frac1{20}\log^6\varphi,
 \end{aligned} &&\label{gold:li6b}\\
 &\begin{aligned}
  &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)}
   (H_{2n}-H_n)\left(\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^2-H_{2n}^{(4)}(\chi_4)\right)=4\operatorname{Li}_6(\varphi^{-1})
   -4\operatorname{Li}_6(-\varphi^{-1})\\
  &\qquad{}-\frac{31}8\operatorname{Li}_6(\varphi^{-2})
   -\frac{15}4\operatorname{Li}_5(\varphi^{-2})\log\varphi
   -\frac74\operatorname{Li}_4(\varphi^{-2})\log^2\varphi
   -\frac{4\pi^6}{945}
   +\frac{15\zeta(5)}4\log\varphi\\
  &\qquad{}-\frac{7\pi^4}{360}\log^2\varphi
   +\frac{\zeta(3)}{10}\log^3\varphi
   +\frac{17\pi^2}{360}\log^4\varphi
   +\frac{\log2}{15}\log^5\varphi
   -\frac{23}{90}\log^6\varphi.
 \end{aligned} &&\label{gold:li6c}
\end{flalign}
\endgroup

\newpage
\noindent\textit{Polylogarithms of weight seven.}
\begingroup
\medmuskip=2mu \thickmuskip=3mu \thinmuskip=2mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\begin{aligned}
  &\sum_{n=0}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n(2n+1)^3}
   \left[ \frac2{(2n+1)^4}-\frac{2H_{2n}^{(2)}(\chi_4)}{(2n+1)^2} +\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^2-H_{2n}^{(4)}(\chi_4) \right]\\
  &\qquad=\operatorname{Li}_7(\varphi^{-1})
   -\operatorname{Li}_7(-\varphi^{-1})
   +\bigl(\operatorname{Li}_6(\varphi^{-1})-\operatorname{Li}_6(-\varphi^{-1})\bigr)\log\varphi\\
  &\qquad{}+\frac12\bigl(\operatorname{Li}_5(\varphi^{-1})-\operatorname{Li}_5(-\varphi^{-1})\bigr)\log^2\varphi
   +\frac16\bigl(\operatorname{Li}_4(\varphi^{-1})-\operatorname{Li}_4(-\varphi^{-1})\bigr)\log^3\varphi\\
  &\qquad{}+\frac{1}{12}\operatorname{Li}_3(\varphi^{-1})\log^4\varphi
   -\frac{\zeta(3)}{120}\log^4\varphi
   +\frac{\pi^2}{360}\log^5\varphi
   -\frac1{63}\log^7\varphi,
 \end{aligned} &&\label{gold:li7a}\\
 &\begin{aligned}
  &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n}
   \Bigl[\left(\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^2-H_{2n}^{(4)}(\chi_4)\right) H_{2n}^{(3)}(\chi_4) -2H_{2n}^{(2)}(\chi_4)H_{2n}^{(5)}(\chi_4)+2H_{2n}^{(7)}(\chi_4)\Bigr]\\
  &\qquad=\frac1{\sqrt5}\Biggl[ 2\zeta(7)
   -2\operatorname{Li}_7(\varphi^{-2})
   -2\operatorname{Li}_6(\varphi^{-2})\log\varphi
   -\operatorname{Li}_5(\varphi^{-2})\log^2\varphi
   -\frac13\operatorname{Li}_4(\varphi^{-2})\log^3\varphi\\
  &\qquad\qquad{}-\frac{2\pi^6}{945}\log\varphi
   +\zeta(5)\log^2\varphi
   -\frac{\pi^4}{270}\log^3\varphi
   +\frac{\zeta(3)}{60}\log^4\varphi
   +\frac{13\pi^2}{1800}\log^5\varphi
   -\frac{13}{315}\log^7\varphi \Biggr],
 \end{aligned} &&\label{gold:li7b}\\
 &\begin{aligned}
  &\sum_{n=1}^{\infty}\frac{(-1)^n\binom{2n}{n}}{16^n}
   (H_{2n}-H_n) \left[\bigl(H_{2n}^{(2)}(\chi_4)\bigr)^3 -3H_{2n}^{(2)}(\chi_4)H_{2n}^{(4)}(\chi_4)+2H_{2n}^{(6)}(\chi_4)\right]\\
  &\qquad=\frac1{\sqrt5}\Biggl[ 12\operatorname{Li}_7(\varphi^{-1})
   -12\operatorname{Li}_7(-\varphi^{-1})
   -12\operatorname{Li}_7(\varphi^{-2})
   -12\operatorname{Li}_6(\varphi^{-2})\log\varphi\\
  &\qquad\qquad{}-6\operatorname{Li}_5(\varphi^{-2})\log^2\varphi
   -2\operatorname{Li}_4(\varphi^{-2})\log^3\varphi
   -\frac{189}{16}\zeta(7)
   +\frac{31\pi^6}{2520}\log\varphi
   -\frac{45\zeta(5)}8\log^2\varphi\\
  &\qquad\qquad{}+\frac{7\pi^4}{360}\log^3\varphi
   -\frac{31\zeta(3)}{40}\log^4\varphi
   +\frac{41\pi^2}{600}\log^5\varphi
   -\frac{\log2}{30}\log^6\varphi
   -\frac{26}{105}\log^7\varphi \Biggr].
 \end{aligned} &&\label{gold:li7c}
\end{flalign}
\endgroup
\end{example}

\begin{proof}
As in Example~\ref{ex:apery}, cancel the $z$-factor in \eqref{eq:integral}
with $0<y<Y$ in both terms. For $j=0,1$ put
\[
 A=\frac{1+j+p+t}{2},\qquad B=\frac{1+j+p-t}{2},\qquad
 R=\frac{Y}{\sqrt{1-Y}} .
\]
Use the normalized beta density with parameters $A,B$ in $x$ and
$y^{j+q}(1-y)^{-(1+j+q)/2}$ in $y$. Take the even part in $t$.
Reflecting $x\mapsto1-x$ in the term with $-t$ replaces the pole by
$(1-y/2)/(1-y+x(1-x)y^2)$ after averaging. Put $s=y/\sqrt{1-y}$ to obtain
\begingroup
\medmuskip=1.5mu \thickmuskip=3mu \thinmuskip=1.5mu
\begin{equation}\label{gold:G}
 \mathcal G_j(p,t,q;R)
 =\frac1{\B(A,B)}\int_0^R\!\int_0^1
 \frac{x^{A-1}(1-x)^{B-1}s^{j+q}}{1+s^2x(1-x)}\,dx\,ds
 =\sum_{n=0}^\infty\frac{(-1)^n(A)_n(B)_n}{(1+j+p)_{2n}}
 \frac{R^{2n+1+j+q}}{2n+1+j+q}.
\end{equation}
\endgroup
Since $s^2x(1-x)\le R^2/4$, the expansion is locally uniform for
$0<R<2$. At $R=1$ the two choices of $j$ give the stated kernels.
For the polylogarithmic sums, Appendix~\ref{app:golden}
also varies the exponent of $1-y$ before reflection.
\end{proof}

\newpage
\section{Products of Dirichlet \texorpdfstring{$L$}{L}-values}\label{sec:products}

We couple a Dougall term to two translates of its initial value.
The initial sum then telescopes to a square. A mixed Taylor
coefficient of this square gives a product of two Dirichlet
$L$-values.
We use the character notation of Example~\ref{ex:thirds}.
For $|x|,|y|<1/2$ let
\[
 T(x)=\sum_{j=0}^\infty
 \left(\frac1{j+1/2-x}+\frac1{j+1/2+x}-\frac2{j+1/2}\right),
 \qquad \Phi(x,y)=(T(x)-T(y))^2.
\]

\begin{example}[Two different characters]\label{ex:twol}
For positive integers $s,t$ we have
\begin{equation}\label{lp:all34}
 -\frac1{24}[u^{2s-1}v^{2t-1}]
 \Phi\left(\frac16+\frac u3,\frac14+\frac v4\right)
 =L(2s,\chi_{-3})L(2t,\chi_{-4}).
\end{equation}
Only the cross term contributes. For $d=3,4$ we have
\[
 [u^{2s-1}]T\left(\frac12-\frac1d+\frac ud\right)
 =d\sum_{k=0}^{\infty}
 \left(\frac1{(dk+1)^{2s}}-\frac1{(dk+d-1)^{2s}}\right)
 =dL(2s,\chi_{-d}).
\]
For $s=t=1$ we can write out the summand explicitly. Put
\begin{align*}
 p&=720n^2-432n+59,&
 F&=\tfrac12(3H_{3n}+2H_{2n}-4H_{4n}-H_n),\\
 X&=\tfrac14 H_{3n}(\chi_{-3})-H_{12n-7}(\chi_{-12}),&
 Y&=\tfrac13 H_{4n}(\chi_{-4})+H_{12n-7}(\chi_{-36}).
\end{align*}
Then
\begin{equation}\label{lp:34}
\begin{aligned}
 &\sum_{n=1}^\infty
 \frac{(-1)^{n-1}\binom{12n}{6n}\binom{6n}{2n}}
 {1728^n n(12n-1)(12n-5)\binom{4n}{n}\binom{3n}{n}^2}
 \Biggl[\left(pF-\frac5n\right)
 \bigl(XY+H_{12n-7}^{(2)}(\chi_{12})\bigr)\\
 &\qquad{}+\frac38(pY-6)H_{3n}^{(2)}(\chi_{-3})
 -\frac23(pX-4)H_{4n}^{(2)}(\chi_{-4})\\
 &\qquad{}-6X\left(F+\frac1n\right)-4Y\left(F-\frac1n\right)\Biggr]
 =L(2,\chi_{-3})L(2,\chi_{-4}).
\end{aligned}
\end{equation}
The character $\chi_{12}=\chi_{-3}\chi_{-4}$ comes from the mixed
derivative. The characters $\chi_{-12}$ and $\chi_{-36}$ omit the
multiples of $2$ and $3$ from $\chi_{-3}$ and $\chi_{-4}$, respectively.
\end{example}

\begin{example}[One character and two weights]\label{ex:samel}
For each character the same binomial coefficients occur in the
square at weight four and the product at weight six.
\begingroup
\medmuskip=2mu \thickmuskip=3mu \thinmuskip=2mu
\renewcommand{\minalignsep}{1pt}
\begin{flalign}
 &\sum_{n=1}^\infty\frac{(-27)^{n-1}}{n^3\binom{2n}{n}^2\binom{3n}{n}}
 \left[(15n-4)H_{3n}^{(2)}(\chi_{-3})+\frac2{3n(3n-1)}\right]
 =L(2,\chi_{-3})^2, &&\label{lp:33}\\
 &\sum_{n=1}^\infty\frac{(-256)^{n-1}}
 {n^3(2n-1)\binom{2n}{n}\binom{4n}{2n}^2}
 \left[(40n^2-24n+3)H_{4n}^{(2)}(\chi_{-4})+\frac1{2n}\right]
 =\frac{L(2,\chi_{-4})^2}{4}, &&\label{lp:44}\\
 &\begin{aligned}
  &\sum_{n=1}^\infty\frac{(-27)^{n-1}}{n^3\binom{2n}{n}^2\binom{3n}{n}}
   \Biggl[(15n-4)H_{3n}^{(4)}(\chi_{-3})
   -\frac{2H_{3n}^{(2)}(\chi_{-3})}{3n-1}\\
  &\qquad{}+\left(H_{3n-1}^{(2)}-\frac59H_{n-1}^{(2)}\right)
    \left((15n-4)H_{3n}^{(2)}(\chi_{-3})+\frac2{3n(3n-1)}\right)\Biggr]
    =2L(2,\chi_{-3})L(4,\chi_{-3}),
 \end{aligned} &&\label{lp:33mix}\\
 &\begin{aligned}
  &\sum_{n=1}^\infty\frac{(-256)^{n-1}}
   {n^3(2n-1)\binom{2n}{n}\binom{4n}{2n}^2}
   \Biggl[(40n^2-24n+3)H_{4n}^{(4)}(\chi_{-4})-H_{4n}^{(2)}(\chi_{-4})\\
  &\quad{}+\left(H_{4n}^{(2)}-\frac14 H_{2n}^{(2)}-\frac14 H_{n-1}^{(2)}\right)
   \left((40n^2-24n+3)H_{4n}^{(2)}(\chi_{-4})+\frac1{2n}\right)\Biggr]
   =\tfrac12 L(2,\chi_{-4})L(4,\chi_{-4}).
 \end{aligned} &&\label{lp:44mix}
\end{flalign}
\endgroup
\end{example}

We prove the square identity in Section~\ref{sec:dougsquare}.
Appendix~\ref{app:products} gives the coefficient extractions for \eqref{lp:34}--\eqref{lp:44mix}.

\newpage
\subsection{A square from two translates}\label{sec:dougsquare}
Let $\Re r>\max(|x|,|y|)$ and $|x|+|y|<1$. Write
\[
 D(t)=(t^2-x^2)(t^2-y^2),\qquad w(t)=\frac{t}{D(t)},\qquad
 U_m=\sum_{j=0}^{m-1}w(r+j).
\]
With $U_\infty=\lim_{m\to\infty}U_m$, the square identity is
\begin{equation}\label{lp:master}
\begin{aligned}
 \mathcal P_r(x,y)
 &=\sum_{n=1}^\infty\frac{(-1)^{n-1}}{n\binom{2n}{n}}
 \frac{\prod_{k=1}^{n-1}(k^2-(x+y)^2)(k^2-(x-y)^2)}
      {\prod_{k=0}^{n-1}D(r+k)}\\
 &\quad{}\times\left[\bigl(5n^2+6(r-1)n+2(r-1)^2-x^2-y^2\bigr)U_n
       +\frac1n\right]=2U_\infty^2 .
\end{aligned}
\end{equation}

At $r=1/2$ partial fractions give
\begin{equation}\label{lp:phi}
 T(x)-T(y)=2(x^2-y^2)U_\infty,\qquad
 \Phi(x,y)=2(x^2-y^2)^2\mathcal P_{1/2}(x,y).
\end{equation}

\begin{proof}
For $t=r+j$ set
\[
 h_n(t)=\frac{(-1)^n}{\binom{2n}{n}}
 \frac{\prod_{k=1}^{n}(k^2-(x+y)^2)(k^2-(x-y)^2)}
      {\prod_{k=0}^{n}D(t+k)},\qquad Q(n,j)=(2t+n)h_n(t).
\]
In the $k$-dependent factor of Dougall's ${}_5F_4$ term,
$(a+2k)\prod_{\nu\in(a,b,c,d)}\Gamma(k+\nu)/\Gamma(k+1+a-\nu)$,
take
\[
 (a,b,c,d,k)=(2x-n,x+y-n,x-y-n,-n,t+n-x).
\]
The four numerator arguments are $t\pm x,t\pm y$ and the
denominator arguments are larger by $n+1$. Since $a+2k=2t+n$,
this gives $Q$ up to a factor independent of $j$.

For the outer difference take $N(n,j)=R_n(t)h_n(t)$, where
\[
 R_n(t)=\frac{2t^2+2(3n+1)t+5n^2+4n+1-x^2-y^2}{2(2n+1)}.
\]
To check $\Delta_nQ=\Delta_jN$, substitute
\[
 \frac{h_n(t+1)}{h_n(t)}=\frac{D(t)}{D(t+n+1)},\qquad
 \frac{h_{n+1}(t)}{h_n(t)}
 =-\frac{(n+1)((n+1)^2-(x+y)^2)((n+1)^2-(x-y)^2)}
 {2(2n+1)D(t+n+1)} .
\]
Since $Q(0,j)=2w(t)$, take the following two translates of $w$ in \eqref{eq:three}.
\[
 P=2w(r+i)-w(t+i)-w(t+n+1+i),\qquad
 L=-w(t+n+1+i),\quad M=L-w(t+i).
\]
Summing $P$ over $i$ gives $U_j+U_{j+n+1}$. The first boundary telescopes since
\[
 \bigl[LQ(n+1,j)-MN(n,j+1)\bigr]_{i=0}
 =\frac{h_n(t)-h_n(t+1)}{2(n+1)(2n+1)}.
\]
To check this, substitute $Q(n+1,j)=Q(n,j)+N(n,j+1)-N(n,j)$
and use
\[
 tR_n(t+1)+(t+n+1)(R_n(t)-2t-n)
 =\frac{D(t+n+1)-D(t)}{2(n+1)(2n+1)}.
\]
Thus Theorem~\ref{thm:coupling} gives
\[
 S_n-S_{n+1}=h_n(r)\left(R_n(r)U_{n+1}+\frac1{2(n+1)(2n+1)}\right).
\]
At $n=0$ the summand after the $i$-sum is
$2w(t)(U_j+U_{j+1})=2(U_{j+1}^2-U_j^2)$, so $S_0=2U_\infty^2$.

On compact subsets of the parameter domain, $w(r+i)=O((1+i)^{-3})$
and the second ratio above is bounded in modulus by $1/4+O(1/n)$
uniformly in $j$. Hence $h_n(r+j)=O(2^{-n}(1+j)^{-4})$.
These bounds give absolute convergence, vanishing distant boundaries
and $S_n\to0$. Summation and a shift of the index give
\eqref{lp:master}, with locally uniform convergence.
\end{proof}

For a faster series sum over $j\ge n$. With $t=r+n$, the boundary
at $j=n$ and the term omitted at the next step give
\begin{equation}\label{lp:fast}
 2U_\infty^2=\sum_{n\ge0}\left[
 \frac{h_n(t)}{2(n+1)(2n+1)}
 +N(n,n)(U_n+U_{2n+1})+Q(n+1,n)(U_n+U_{2n+2})\right].
\end{equation}
Here $h_{n+1}(r+n+1)/h_n(r+n)\to-1/1024$ and $h_{n+1}(r)/h_n(r)\to-1/4$.

\clearpage
\appendix
\section{Ordinary Taylor coefficients for Example~\ref{ex:origin}}\label{app:ordinary}

Apply each row below to both sides of \eqref{eq:six}. The left
column gives the resulting equation. Here $[1]$ takes the constant
term, and $[a^2c]$ takes the coefficient of $a^2c$ with all other
exponents zero. There are no factorial multipliers.
Equation~\eqref{eq:axiszero} uses the axis identity alone.

\begingroup
\medmuskip=1.85mu
\renewcommand{\arraystretch}{1.20}
\par\smallskip\noindent\(\begin{array}{@{}l@{\quad}l@{}}
 \multicolumn{2}{@{}l}{\mbox{\textit{Degrees zero, one and two}}}\\[2pt]
 \mbox{\eqref{eq:constant}} & \tfrac{1}{2}[1]\\[1pt]
 \mbox{\eqref{eq:firstA}} & 4\bigl(-[a]+3[c]-[d]\bigr)\\[1pt]
 \mbox{\eqref{eq:firstB}} & 4\bigl(-[a]+7[c]-4[d]\bigr)\\[1pt]
 \mbox{\eqref{eq:firstC}} & 4\bigl(-2[c]+[d]\bigr)\\[1pt]
 \mbox{\eqref{eq:left}} & \tfrac{4}{7}\bigl([ad]-[ae]+2[ce]-3[cf]+[df]\bigr)\\[1pt]
 \mbox{\eqref{eq:right}} & -[ab]+3[ad]-2[ae]+3[cd]-[ce]-3[d^2]\\[1pt]
 \mbox{\eqref{eq:sun}} & \tfrac{1}{14}\bigl(-14[ab]+18[ad]-55[ae]+51[af]-39[cd]+40[ce]\bigr)\\[1pt]
 \mbox{\eqref{eq:prod}} & \tfrac{2}{7}\bigl(4[a^2]+7[ac]-[ad]-[ae]-5[af]\bigr)\\[1pt]
 \mbox{\eqref{eq:nest}} & 2\bigl([ce]-2[cf]+[df]\bigr)\\[7pt]
 \multicolumn{2}{@{}l}{\mbox{\textit{Degree three}}}\\[2pt]
  \mbox{\eqref{eq:E}} & 4\bigl(-4[a^2c]-3[a^2e]+5[abc]-[ac^2]-5[acd]+7[ad^2]-[aef]-5[cde]+10[cf^2]-[d^2f]\bigr)\\[3pt]
 \mbox{\eqref{eq:AA}} & 2\bigl(35[a^3]+19[abc]+15[ac^2]-28[acd]+9[acf]+15[ad^2]\\
 &\quad{}-3[ae^2]-11[aef]-7[c^3]-19[cde]-10[d^3]\bigr)\\[3pt]
 \mbox{\eqref{eq:AB}} & 4\bigl(40[a^2e]-8[abc]+3[abd]+40[ac^2]+8[ace]-38[ad^2]\\
 &\quad{}+63[ade]-57[aef]-16[c^2d]+51[cde]-62[cf^2]+54[d^2f]\bigr)\\[3pt]
 \mbox{\eqref{eq:BB}} & 16\bigl(-95[a^3]+48[a^2b]+91[a^2e]-76[abc]+26[acd]-20[acf]\\
 &\quad{}+27[ade]-46[ae^2]-93[c^3]+[c^2e]-62[cf^2]+92[d^2f]\bigr)\\[3pt]
  \mbox{\eqref{eq:hC}} & \tfrac{8}{7}\bigl(26[a^2e]-24[abc]+40[acd]+17[ace]-29[acf]-25[ad^2]+14[ade]-21[adf]-4[aef]+15[cd^2]\bigr)
\end{array}\)\par\smallskip
\renewcommand{\arraystretch}{1.20}
\par\smallskip\noindent\(\begin{array}{@{}l@{\quad}l@{}}
 \multicolumn{2}{@{}l}{\mbox{\textit{Degree four}}}\\[4pt]
  \mbox{\eqref{eq:G}} & 4\bigl(-9[a^4]+3[a^3b]-6[a^3d]-2[a^2bc]+2[a^2bd]+2[a^2c^2]-5[a^2d^2]+5[a^2e^2]+[a^2ef]\\
 &\quad{}-4[abc^2]+[abd^2]+2[ac^2d]+2[acd^2]-6[ad^3]+4[c^3f]-6[cf^3]+7[d^2f^2]\bigr)\\[5pt]
  \mbox{\eqref{eq:AD}} & 8\bigl(-2[a^3b]+2[a^2b^2]+2[a^2bc]-2[a^2cd]+[a^2f^2]+2[abc^2]-2[acde]\\
 &\quad{}+[acf^2]-2[ad^3]+2[c^4]+2[c^3f]-2[c^2ef]-[c^2f^2]-2[cd^2f]\bigr)\\[7pt]
 \multicolumn{2}{@{}l}{\mbox{\textit{Degree five}}}\\[4pt]
  \mbox{\eqref{eq:I}} & 4\bigl(23[a^5]-15[a^4b]+31[a^4d]-24[a^4e]-6[a^3b^2]+8[a^3bc]-11[a^3bd]-4[a^3ce]\\
 &\quad{}+14[a^3de]-18[a^3e^2]+3[a^3ef]-20[a^2b^2c]-3[a^2be^2]+2[a^2cdf]-10[a^2d^3]+33[a^2d^2e]\\
 &\quad{}+10[a^2de^2]-5[a^2e^2f]-4[abc^2d]+[abc^2e]-4[abd^2f]+9[ac^2e^2]+2[ac^2f^2]+31[acd^2e]\\
 &\quad{}+2[acde^2]-4[ace^2f]+15[acf^3]-2[ad^3e]-19[ad^3f]+7[c^4d]-20[c^3d^2]+24[c^3df]\\
 &\quad{}+13[c^3e^2]-[c^3f^2]+16[c^2d^2e]-5[c^2def]+20[c^2ef^2]+15[cd^3e]-11[cdf^3]+8[cf^4]\bigr)
\end{array}\)\par\smallskip
\endgroup

\subsection{A quadratic calculation}
We illustrate the entry for \eqref{eq:left}. Combine the five
coefficients in parentheses with their reflections. On a single copy
of $Q_n$ the resulting operation is
\[
 \mathcal C=[ad]+[bf]-[ae]-[bc]+4[ce]-3[cf]-3[de]+2[df].
\]
It kills $(a+b+c+d+e+f)$ times any linear form and every quadratic
in a single pair $(a,b)$, $(c,d)$ or $(e,f)$. By \eqref{eq:logP},
the outer product of the three $P_n$ can therefore be replaced by
one in this calculation. The term $-1$ contributes zero.

In \eqref{eq:explicitQ} the first fraction contributes $7/(32n^2)$
under $\mathcal C$. The bracket $R_n$ has linear part
$7(a+2b+c+2d)/16$ and $\mathcal C R_n=0$.
Write $J=b+d-e-f$. The linear part of the quotient of four $P$
factors in $T_n$ is a multiple of $J$. By \eqref{eq:logP} its
quadratic part lies in the span of
\[
 J^2,\qquad e^2+f^2-(a+b-c)^2-(c+d-a)^2,\qquad
 (e+f)^2-(b+d)^2.
\]
The operation $\mathcal C$ kills all three, as well as
$J(b+d)$ and $J(e-f-2(c+d-a))$. Since $a+2b+c+2d$ differs from
$J$ by the sum of the six parameters, all cross terms vanish.
The odd denominators involve only $b+d$ and give zero.
For the even denominators we obtain
\[
 \mathcal C\left(-\frac{k+e}{(2k+e+f)(k+c+d-a)}\right)
 =\frac{14}{(2k)^3}.
\]
In fact, $\mathcal C$ takes the values $-2,1,2$ on
$(c+d-a)^2,(c+d-a)(e+f),e(c+d-a)$, respectively.
Thus, over $n^3\binom{2n}{n}^3$, the numerator in \eqref{eq:left} is
\[
 \frac{32}{7}\left(\frac7{32n^2}
 +\frac{21n-8}{8}\sum_{k=1}^{n-1}\frac{14}{(2k)^3}\right)
 =(21n-8)H_{n-1}^{(3)}+\frac1{n^2}.
\]
On the integral side, the five coefficients in parentheses give,
by \eqref{eq:words} and duality,
\[
 \zeta(5)+4\zeta(4,1)-\zeta(2,3)-2\zeta(3,2)
 =\frac{31}{2}\zeta(5)-\frac43\pi^2\zeta(3).
\]
The factor $4/7$ gives the claimed value.

\subsection{Verification of all rows}
The script \mbox{\emph{example\_one.py}} compares both sides by exact rational arithmetic. On the series side use the expansion of
Section~\ref{sec:ranks}, with $a,b,c,d,e,f$ as indeterminates.
At degree $m$ multiply the summand by $n^3\binom{2n}{n}^3$.
For a word of weight $w$, take out the common factor
\[
 21n-8\quad(w=m+1),\qquad n^{w-m}\quad(0\le w\le m).
\]
The remaining coefficient is a homogeneous polynomial of degree $m$
with rational coefficients. For the terms containing $T_n$, sum
over the possible positions of its distinguished index in the word.
All other terms use the ordinary product at every index. Apply the
listed combination to these polynomials.

For the displayed numerator in Example~\ref{ex:origin}, expand each
$H_{2n-1}^{(r)}$ over both parities and each $H_{n-1}^{(r)}$ over even
indices with multiplier $2^r$. In a product, order the indices and
merge equal ones by adding their exponents. For \eqref{eq:nest} first
use $1/(j(2j+1))=1/j-2/(2j+1)$. Comparing the two expansions gives
zero in each of the $3^{m+1}$ columns, including the empty word.
This establishes the summand identities for every $n$.

On the integral side expand the geometric series in \eqref{eq:words}
through degree $m$ and multiply by
\[
 \exp\left(\sum_{r=2}^{m}\frac{(-1)^r\zeta(r)}r
 \bigl((a+b)^r-a^r-b^r\bigr)\right)
\]
to the same degree. Reduce the resulting values of weight $m+3$
by duality, the shuffle and stuffle products, and the depth-two sum
formula \cite{BBBL}. More explicitly, for each weight take the
differences of dual words, the differences of the two products for
all pairs of convergent words, and
$\sum_{j=2}^{w-1}\zeta(j,w-j)-\zeta(w)$ at weight $w\ge3$.
Include products of lower-weight relations with convergent words.
Rational elimination gives the following spanning lists.
\[
 \begin{array}{c|r|l}
 w&\text{rank of relations}&\text{remaining values}\\ \hline
 3&1&\zeta(3)\\
 4&3&\pi^4\\
 5&6&\zeta(5),\ \pi^2\zeta(3)\\
 6&14&\zeta(3)^2,\ \pi^6\\
 7&29&\zeta(7),\ \pi^2\zeta(5),\ \pi^4\zeta(3)\\
 8&60&\zeta(5,3),\ \zeta(3)\zeta(5),\ \pi^2\zeta(3)^2,\ \pi^8
 \end{array}
\]
For instance, the degree-five row has coordinates
$(0,0,0,79/453600)$ at weight eight. The same comparisons give the
right sides of all the other rows. Only the stated relations are
used, so independence of the remaining values is unnecessary.

\section{Ordinary Taylor coefficients for Example~\ref{ex:ram}}\label{app:half}

Let $X,Y,Z$ be independent beta variables with respective shapes
\[
 (\tfrac12+a,\tfrac12+b),\qquad
 (\tfrac12+c,\tfrac12+d),\qquad
 (\tfrac12+e,\tfrac12+f).
\]
Write $\lambda=b+d$, $\mu=a+f$, $w=(\lambda+\mu)/2$ and set
\[
 J=\mathbb E\frac1{1-XY},\qquad
 \bar J=\mathbb E\frac1{1-(1-X)Z},\qquad
 U=\mathbb E\frac1{(1-XY)(1-(1-X)Z)}.
\]
The two axes have poles at $\lambda=0$ and $\mu=0$, respectively.
We take ordinary coefficients of their regularized sum
\begin{equation}\label{eq:halfdef}
 \mathcal R=8\bigl[\lambda J+\mu\bar J+w(U-J-\bar J)\bigr].
\end{equation}
Indeed, the moment calculation in \eqref{eq:reg} gives
\[
 \lambda J=c+d+(\tfrac12+a+b-c)\,\mathbb E\frac{1-X}{1-XY}.
\]
Reflection gives the formula for $\mu\bar J$. The remaining
expectation $U-J-\bar J$ has integrand
\[
 \frac{XY(1-X)Z}{(1-XY)(1-(1-X)Z)}-1,
\]
which lies in $[-1,0]$. These formulas continue \eqref{eq:halfdef}
from $\Re\lambda,\Re\mu>0$ to a neighborhood of the origin.

\subsection{Coefficient combinations}
Each row acts on $\mathcal R$ with the same convention as in
Appendix~\ref{app:ordinary}.
\begingroup
\renewcommand{\arraystretch}{1.30}
\par\smallskip\noindent\(\begin{array}{@{}l@{\qquad}l@{}}
 \multicolumn{2}{@{}l}{\mbox{\textit{Degrees zero, one and two}}}\\[4pt]
 \mbox{\eqref{eq:ram0}} & [1]\\[2pt]
 \mbox{\eqref{eq:ram1}} & [a]\\[2pt]
 \mbox{\eqref{eq:ram2a}} & 4\bigl(2[ac]-3[ad]-[ae]\bigr)\\[2pt]
 \mbox{\eqref{eq:ram2b}} & 2\bigl([ac]-2[ad]+[cf]\bigr)\\[2pt]
 \mbox{\eqref{eq:ram2}} & [ae]-[ad]+2[cf]\\[2pt]
 \mbox{\eqref{eq:ram2c}} & 2\bigl([ab]+2[ad]\bigr)\\[7pt]
 \multicolumn{2}{@{}l}{\mbox{\textit{Degree three}}}\\[4pt]
 \mbox{\eqref{eq:ram3a}} & \tfrac{16}{7}\bigl([a^3]-[a^2d]-3[ade]+2[adf]\bigr)\\[2pt]
 \mbox{\eqref{eq:ram3b}} & 4\bigl(2[a^2c]-2[ade]-[af^2]+[cf^2]\bigr)\\[2pt]
 \mbox{\eqref{eq:ram3c}} & 4\bigl(4[ace]+[ad^2]-3[cf^2]\bigr)\\[2pt]
 \mbox{\eqref{eq:ram3d}} & 4\bigl([abd]-[ace]\bigr)\\[2pt]
 \mbox{\eqref{eq:ram3e}} & 4\bigl([ac^2]-[c^2f]\bigr)\\[2pt]
 \mbox{\eqref{eq:ram3f}} & 4\bigl([ace]-2[cf^2]-[d^3]\bigr)\\[7pt]
 \multicolumn{2}{@{}l}{\mbox{\textit{Degree four}}}\\[4pt]
  \mbox{\eqref{eq:ram4p}} & 7[a^3d]-[a^2b^2]-4[a^2bd]+[a^2d^2]+3[ac^2e]+6[acf^2]-6[ad^2e]+6[c^2d^2]+2[cdf^2]\\[4pt]
  \mbox{\eqref{eq:ram4}} & \tfrac12\bigl(2[a^3f]-[a^2bf]+[a^2c^2]+[ac^2d]-[acd^2]+[ae^3]-[cd^3]+[cd^2f]\bigr)\\[4pt]
 \mbox{\eqref{eq:ram4a}} & 2\bigl([a^2ef]+[cd^3]-[a^3e]-[aef^2]\bigr)\\[2pt]
 \mbox{\eqref{eq:ram4b}} & 8\bigl(2[c^3f]+[d^4]-2[ac^3]\bigr)
\end{array}\)\par\smallskip
\endgroup

\subsection{The shifted series}
Define the shifted product by
\[
 P_n^*(s,t)=
 \frac{(\tfrac12+s)_n(\tfrac12+t)_n(2n)!}
 {(\tfrac12)_n^2(1+s+t)_{2n}},\qquad
 D_n=\frac{P_n^*(e,f)}{P_n^*(a+b-c,c+d-a)}.
\]
In \eqref{eq:explicitQ} increase $n$ by one and subtract $1/2$ from
each parameter. Denote the initial fraction and the first square
bracket after this substitution by $C_{n+1}^*$ and $R_{n+1}^*$.
The last bracket becomes $(1/\lambda+T_n^*)/D_n$, where
\[
 T_n^*=\sum_{j=0}^{n-1}\left(
 \frac{D_{j+1}}{2j+2+\lambda}
 -\frac{(2j+1+2e)D_j}{(2j+1+e+f)(2j+1+2c+2d-2a)}
 \right).
\]
For $\Re\lambda,\Re\mu>0$, continue \eqref{eq:six} to the
shifted parameters and multiply by $(a+b)(c+d)(e+f)$ to obtain $U$.
Along the shift the integral converges locally uniformly, and the
terms of the series decay geometrically up to a polynomial factor. The contribution of $J$ to its series is precisely
the term $R_{n+1}^*/(\lambda D_n)$ inside the brackets, by
\eqref{eq:axis} and \eqref{eq:rg}. Its reflection gives $\bar J$.
Thus \eqref{eq:halfdef} becomes
\begin{equation}\label{eq:halfseries}
\mathcal R=8\sum_{n=0}^\infty\frac{\binom{2n}{n}^3}{4096^n}
 P_n^*(a,b)P_n^*(c,d)P_n^*(e,f) \sum_{\rm sym}
 \left[w\left(C_{n+1}^*-\tfrac12\right)
 +R_{n+1}^*\,\frac{1+wT_n^*}{D_n}\right].
\end{equation}
Here $\sum_{\rm sym}$ adds the expression with
$(a,b,c,d,e,f)$ replaced by $(b,a,e,f,c,d)$. Both poles have
disappeared from the summand, and the series converges locally
uniformly near zero.

For example, at zero $16R_{n+1}^*=42n+5$ and
$T_n^*=H_n-H_{2n}$. The linear term of $P_n^*(s,t)$ is
$(s+t)(H_{2n}-H_n)$. In \eqref{eq:halfseries} the terms from
$D_n$ and $wT_n^*$ cancel in the coefficient of $a$ after
reflection. By \eqref{eq:rg},
\[
 16[a]R_{n+1}^*=7,\qquad 16[b]R_{n+1}^*=14,\qquad C_{n+1}^*(0)=1/16.
\]
The rational part of the numerator is therefore
$(7+14)/2+8(1/16-1/2)=7$, as in \eqref{eq:ram1}.

For the higher degrees we use the words of Section~\ref{sec:ranks}
with indices $1\le i\le 2n$. The numerator factors of $P_n^*$
occur at odd indices, so the two parities are interchanged.
In the term containing $T_n^*$, the third pair of parameters changes
from $(e,f)$ to $(a+b-c,c+d-a)$ at the selected index.
Use the first pair there for $i=2j+2$ and the second for $i=2j+1$,
and include the corresponding rational factor in $T_n^*$.
For a word of weight $s$ in degree $m$, the common multiplier is
\[
 42n+5\quad(s=m),\qquad (2n+1)^{1+s-m}\quad(0\le s<m).
\]
This follows by expanding the two rational factors $C_{n+1}^*$
and $R_{n+1}^*$ in powers of $1/(2n+1)$. There are $3^m$
columns including the empty word.

\subsection{Evaluation by beta integrals}
First impose $d=-c$ and $f=-e$. Averaging over $Y$ and $Z$ gives
$(1-X)^{-1/2-c}$ and $X^{-1/2-e}$, respectively. Hence, with
$A=\tfrac12+a$ and $B=\tfrac12+b$,
\begin{equation}\label{eq:halfbeta}
 \frac{\B(A,B)}4\mathcal R
 =(\lambda+\mu)\B(\mu,\lambda)
 +(\lambda-\mu)\bigl[\B(A,\lambda)-\B(B,\mu)\bigr].
\end{equation}
The polar parts of the beta functions are $1/\lambda+1/\mu$,
$1/\lambda$ and $1/\mu$, respectively. Their combined contribution
is $4$. The regular parts contribute no linear term, giving
$[a]\mathcal R=32\log 2/\pi$. For higher coefficients use
$c=b-\lambda$ and $e=a-\mu$ and expand the gamma functions.
In degrees zero through four the resulting rows in the word
expansion have ranks $1,1,2,5,10$, respectively.

Three additional evaluations suffice for the displayed series.
We give one in each degree from two to four. Write
$g(t)=\sqrt\pi\,\Gamma(1+t)/\Gamma(\tfrac12+t)$.

\smallskip\noindent\textit{Degree two.}
For $(a,b,c,d,e,f)=(0,t,0,-t,0,0)$ we have $\lambda=\mu=0$.
Evaluating the two residues gives
\[
 \frac{\pi}{8}\mathcal R(0,t,0,-t,0,0)
 =\Gamma(1+t)\Gamma(1-t)+g(t).
\]
Indeed, when $B+D=1$ the residue of $J$ is
$\Gamma(A+B)\Gamma(C+D)/(\Gamma(A)\Gamma(C))$,
the coefficient of $1/i$ in $\mathbb E[(XY)^i]$.
The coefficient of $t^2$ in the display is $2\log^2 2$.

\smallskip\noindent\textit{Degree three.}
For $(a,b,c,d,e,f)=(t,0,0,-t,0,0)$ we have $w=0$ and
$\pi t\bar J=g(t)^2$. Apply Euler's transformation
\[
 {}_2F_1(1,\tfrac12;1-t;x)
 =(1-x)^{-1/2-t}{}_2F_1(-t,\tfrac12-t;1-t;x)
\]
to the $Y$-average in $J$. Integration over $X$ gives
\[
 -\pi t J=\Gamma(1+t)\Gamma(1-t)
 \sum_{k\ge0}\frac{(-t)_k(\tfrac12)_k}{(1-t)_k\,k!}
 \prod_{j=0}^{k-1}\left(1-\frac{t^2}{(j+\tfrac12)^2}\right).
\]
With the product replaced by one the sum is $g(-t)$ by Gauss's
formula. Since $(-t)_k/(1-t)_k=-t/(k-t)$ for $k\ge1$, the product
first changes the cubic coefficient. Its contribution is
\[
 \sum_{k\ge1}\frac{(\tfrac12)_k}{k!\,k}
 \sum_{j=0}^{k-1}\frac1{(j+\tfrac12)^2}
 =4\int_0^{\pi/2}\frac{u^2}{\sin u}\,du=8\pi G-14\zeta(3).
\]
Indeed, multiplying the summand by $kx^k$ and summing gives
$2\arcsin^2\!\sqrt{x}/\sqrt{1-x}$. This follows by multiplying
the series by $\sqrt{1-x}$ and differentiating. Integrate against
$dx/x$ and set $x=\sin^2u$. Integration by parts with the Fourier series
\[
 \log\tan(u/2)=-2\sum_{j\ge0}\frac{\cos((2j+1)u)}{2j+1}
\]
gives the second equality. Consequently
\[
 [t^3]\frac{\pi}{8}\mathcal R(t,0,0,-t,0,0)
 =\frac{28}{3}\log^3 2-\frac{4\pi^2}{3}\log 2-12\zeta(3)+8\pi G .
\]

\smallskip\noindent\textit{Degree four.}
Set $(a,b,c,d,e,f)=(0,0,r,0,-p,p)$. Only $p(U-J)$ in
$\mathcal R/4$ contributes to $[p^2r^2]$.
The $Z$-average gives $X^{p-1/2}$. Euler's transformation of
the $Y$-average now yields
\[
 \pi(U-J)=\int_0^1\frac{x^{p-1}-x^{-1/2}}{1-x}
 \left(1+\sum_{k\ge1}\frac{(\tfrac12)_k}{k!}\frac{r}{k+r}x^k\right)\,dx
 \qquad (\Re p>0).
\]
After taking $[r^2]$ the integral is regular at $p=0$. Integrating
$x^{k-1}\log x/(1-x)$ gives
\begin{equation}\label{eq:halfmixed}
 [p^2r^2]\frac{\pi}{4}\mathcal R(0,0,r,0,-p,p)
 =\sum_{k\ge1}\frac{(\tfrac12)_k}{k!\,k^2}
 \bigl(\zeta(2)-H_{k-1}^{(2)}\bigr).
\end{equation}
To evaluate this sum, put $x=4t/(1+t)^2$ for $0<t<1$. Then
\[
 \sum_{k\ge1}\frac{(\tfrac12)_k x^k}{k!\,k}=2\log(1+t),\qquad
 \sqrt{1-x}\sum_{k\ge1}\frac{(\tfrac12)_k H_k^{(2)}x^k}{k!}
 =-2\operatorname{Li}_2(-t).
\]
The first equality follows by integrating the binomial series.
The derivative of the second left side with respect to $x$ is
the first series divided by $x\sqrt{1-x}$, and
$dx/(x\sqrt{1-x})=dt/t$. Thus
\[
 \sum_{k\ge1}\frac{(\tfrac12)_k H_k^{(2)}}{k!\,k^2}
 =2\int_0^1\log\frac{4t}{(1+t)^2}\operatorname{Li}_2(-t)\,\frac{dt}{t}
 =3\zeta(4)-3\log 2\,\zeta(3).
\]
For the last step use $d\operatorname{Li}_2(-t)=-\log(1+t)\,dt/t$
and integrate the other terms by parts. The beta integral gives
$g(r)=1+\sum_{k\ge1}(\tfrac12)_k r/(k!(k+r))$.
Substituting $H_{k-1}^{(2)}=H_k^{(2)}-k^{-2}$ in
\eqref{eq:halfmixed} therefore gives
\[
 -\zeta(2)[r^2]g(r)-[r^4]g(r)-3\zeta(4)+3\log 2\,\zeta(3)
 =\frac74\zeta(4)-\log 2\,\zeta(3)-\frac23\log^4 2 .
\]

\subsection{Verification of the combinations}
The script \mbox{\emph{example\_two.py}} uses the polynomial and
finite sum operations in \mbox{\emph{example\_one.py}}.
First it compares the row for each equation with the corresponding
summand of Example~\ref{ex:ram} in all $3^m$ columns.
Next it expands \eqref{eq:halfbeta} in $a,b,\lambda,\mu$ and
appends the additional evaluation of the appropriate degree.
For each row, rational elimination expresses its word coefficients
as a combination of these evaluated rows. Applying the same
combination to their values gives the right side of the equation.
This checks each identity without assuming linear independence
of the harmonic sums or the constants.

\section{Ordinary Taylor coefficients for Example~\ref{ex:thirds}}\label{app:thirds}

Shift the initial shapes to
\[
 (A,B,C,D,E,F)=(\tfrac43+a,\tfrac23+b,\tfrac43+c,1+d,\tfrac23+e,1+f).
\]
To match the axis in \eqref{eq:axis}, take $E=A+B-C$ and $F=C+D-A$.
Thus $e=a+b-c$, $f=c+d-a$, and four parameters remain free.
Including the first term of the inverse binomial series gives
\begin{equation}\label{eq:thirdT}
 \mathcal T(a,b,c,d)=\frac{1}{1+3c+3d}
 \sum_{k=0}^\infty
 \frac{(\tfrac13+a)_k(\tfrac13+c)_k}
 {(1+a+b)_k(\tfrac43+c+d)_k}.
\end{equation}
The change of variables
\begin{equation}\label{eq:thirdF}
 \mathcal F(x,y,z,h)=
 \mathcal T\left(\frac{x-z-h}{3},\frac{z+h}{3},
                  \frac{h-z}{3},\frac{x+y-h}{3}\right)
\end{equation}
separates ordinary harmonic numbers from the two characters.
Only two restrictions are needed, namely $x=0$ and $y=h=0$.

\subsection{Coefficient combinations}
Either column gives the indicated equation. All coefficients are taken
at zero, including those in which a variable is omitted.
\begingroup
\renewcommand{\arraystretch}{1.28}
\par\smallskip\noindent\(\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
 \text{Equation}&\text{Applied to }\mathcal T&\text{Applied to }\mathcal F\\[2pt]\hline
 \mbox{\eqref{exinv:base}} & \tfrac12[1] & \tfrac12[1]\\[3pt]
 \mbox{\eqref{exinv:ordinary}} & -\tfrac16\bigl([a]+[d]\bigr) & -\tfrac12[x]\\[2pt]
 \mbox{\eqref{exinv:principal}} & -\tfrac16[d] & -\tfrac12[y]\\[2pt]
 \mbox{\eqref{exinv:character}} & \tfrac16\bigl([d]-2[c]\bigr) & \tfrac12[z]\\[6pt]
 \mbox{\eqref{exinv:second}} & \tfrac1{18}\bigl([ab]+[ac]-[ad]-2[a^2]\bigr) & -\tfrac12[h^2]\\[2pt]
 \mbox{\eqref{exinv:square}} & \tfrac19\bigl([a^2]+[ad]+[d^2]\bigr) & [x^2]\\[2pt]
 \mbox{\eqref{exinv:zeta}} & \tfrac1{18}\bigl([ac]+[bc]-[bd]+2[c^2]\bigr) & -\tfrac12[xz]\\[2pt]
 \mbox{\eqref{exinv:prsquare}} & \tfrac19[d^2] & [y^2]\\[2pt]
 \mbox{\eqref{exinv:charsquare}} & \tfrac19\bigl([ac]-[bc]+2[c^2]-[cd]+[d^2]\bigr) & [z^2]\\[2pt]
 \mbox{\eqref{exinv:product}} & \tfrac19\bigl([cd]-[d^2]\bigr) & -\tfrac12[yz]\\[6pt]
 \mbox{\eqref{exinv:cube}} & -\tfrac19\bigl([a^3]+[a^2d]+[ad^2]+[d^3]\bigr) & -3[x^3]\\[2pt]
  \mbox{\eqref{exinv:mixed}} & \tfrac1{54}\bigl(-2[a^2c]+2[abc]-[acd]-2[b^2c]+[bcd]+6[c^3]-2[c^2d]\bigr) & -\tfrac12[zh^2]\\[2pt]
 \mbox{\eqref{exinv:prmixed}} & \tfrac1{54}\bigl(2[a^2d]-[abd]-[acd]+2[ad^2]\bigr) & \tfrac12[yh^2]\\[2pt]
 \mbox{\eqref{exinv:prcube}} & -\tfrac19[d^3] & -3[y^3]\\[2pt]
 \mbox{\eqref{exinv:double}} & \tfrac1{27}\bigl(3[d^3]-2[cd^2]\bigr) & [y^2z]\\[6pt]
 \mbox{\eqref{exinv:fourth}} &
 \tfrac1{81}\displaystyle\sum_{i+j+k+l=4}(-1)^{i+l}[a^i b^j c^k d^l] & [h^4]\\[4pt]
 \mbox{\eqref{exinv:power}} & \tfrac4{27}\bigl([a^4]+[a^3d]+[a^2d^2]+[ad^3]+[d^4]\bigr) & 12[x^4]
\end{array}\)\par\smallskip
\endgroup
To check the columns, observe that $h\mapsto x-h$ interchanges the
two numerator parameters in \eqref{eq:thirdT} and fixes both
denominators. Hence the homogeneous terms of $\mathcal F$ are
linear combinations of $x^iy^jz^k(h(x-h))^l$. Apply the operators for
$\mathcal T$ to these monomials after substituting
\[
 x=3(a+b),\qquad y=\tfrac32(c+2d-2a-b),\qquad
 z=\tfrac32(b-c),\qquad h=\tfrac32(b+c).
\]
For each monomial the result agrees with the entry for $\mathcal F$.
For instance the symmetry gives $[h]\mathcal F=0$, so that
$(-[a]+[b]+[c]-[d])\mathcal T=0$. Hence the row for
\eqref{exinv:character} follows from
\[
 \tfrac12[z]\mathcal F
 =\tfrac16(-[a]+[b]-[c])\mathcal T
 =\tfrac16([d]-2[c])\mathcal T .
\]

\subsection{Grouping the summands in threes}
Write $\eta_j=y\chi_9(j)-z\chi_{-3}(j)$. We claim that
\begin{equation}\label{eq:thirdprod}
 \frac{\mathcal F(x,y,z,h)}{2}
 =\sum_{n=1}^\infty\frac{1}{n\binom{2n}{n}}
 \prod_{j=1}^{n-1}
 \left(1+\frac{h+y-\eta_{2j}}{j}\right)
 \left(1+\frac{x-h+y-\eta_{2j}}{j}\right)
 \prod_{j=1}^{2n-1}\frac{j}{j+x+\eta_j}.
\end{equation}
Let $s_n$ be the summand. Its first term is $1/(2(1+3c+3d))$, and
\[
 \frac{s_{n+1}}{s_n}
 =\frac{(n+h+y-\eta_{2n})(n+x-h+y-\eta_{2n})}
 {(2n+x+\eta_{2n})(2n+1+x+\eta_{2n+1})}.
\]
For the next calculation let $A,\ldots,F$ denote the shapes at
step $m+1$, with $m$ added to each initial shape. The three ratios
for $n=3m+1,3m+2,3m+3$, in order, are
\[
 \frac{(A-1)(C-1)}{(B+D-1)(A+B-1)},\qquad
 \frac{BE}{(C+D-1)(B+D)},\qquad
 \frac{DF}{(A+B)(C+D)} .
\]
Since $DF-BE=(C+D-A-B)(B+D)$, the last two ratios and
\eqref{eq:rg} give
\[
 (C+D-1)\frac{s_{3m+2}+s_{3m+3}+s_{3m+4}}{s_{3m+2}}
 =C+D-1+\frac{BE}{B+D}\left(1+\frac{DF}{(A+B)(C+D)}\right)
 =R_{m+1}.
\]
Multiplying the same two ratios by the first ratio at the next step
gives
\[
 \frac{s_{3m+5}}{s_{3m+2}}
 =\frac{C+D+1}{C+D-1}
 \frac{\B(A+1,B+1)\B(C+1,D+1)\B(E+1,F+1)}
      {\B(A,B)\B(C,D)\B(E,F)} .
\]
Hence each block is proportional to $L(m+1,0,0)$ by \eqref{eq:rg}.
We fix the factor at $m=0$, revert to the initial shapes and use
\eqref{eq:axis} to obtain
\begin{align*}
 \sum_{n\ge1}s_n
 &=s_1+s_2\frac{B+D-1}{C+D-1}
     \sum_{m\ge0}\frac{L(m+1,0,0)}{P(1,0,0)}\\
 &=s_1\left[1+\frac{(A-1)(C-1)}{(A+B-1)(C+D-1)}
     \sum_{k\ge0}\frac{(A)_k(C)_k}{(A+B)_k(C+D)_k}\right]
 =\frac{\mathcal F}{2}.
\end{align*}
Both series converge locally uniformly near the origin.
The ratio $s_{n+1}/s_n$ tends to $1/4$ and the $k$th term of
\eqref{eq:thirdT} is $O(k^{-1-\epsilon})$ for some $\epsilon>0$.

\subsection{Two evaluations}
When $x=0$ the factor $(1+a+b)_k$ in \eqref{eq:thirdT} is $k!$.
Gauss's summation formula gives
\begin{equation}\label{eq:thirdgamma}
 \mathcal F(0,y,z,h)=
 \frac{\Gamma((1+y-z)/3)\Gamma((2+y+z)/3)}
 {3\Gamma(1+(y+h)/3)\Gamma(1+(y-h)/3)}.
\end{equation}
Reflection at $y=0$ gives \eqref{exinv:thirds}.
The other specialization gives
\begin{equation}\label{eq:thirdalt}
 \mathcal F(x,0,z,0)=\sum_{k\ge0}(-1)^k
 \left(\frac1{3k+1+x-z}+\frac1{3k+2+x+z}\right).
\end{equation}
To prove this, set $t=(1-z)/3$ and $u=x/3$ in \eqref{eq:thirdT}. Then
\[
 3\mathcal F(x,0,z,0)
 =\sum_{k\ge0}\frac{(t)_k}{(1+u)_k(k+t+u)}
 =\int_0^1 r^{t+u-1}\,{}_2F_1(1,t;1+u;r)\,dr.
\]
For real $u>0$ near zero, Euler's transformation followed by the
incomplete beta integral gives
\[
 {}_2F_1(1,t;1+u;r)
 =u(1-r)^{u-t}r^{-u}\int_0^r s^{u-1}(1-s)^{t-u-1}\,ds .
\]
Now $R=r(1-s)/(1-r)$, $S=s(1-r)/(1-s)$ map $0<s<r<1$ onto
$R>0$, $0<S<\min(R,1/R)$. The inverse has Jacobian
$(1-RS)/((1+R)(1+S))$. Thus
\[
 3\mathcal F(x,0,z,0)
 =u\int_0^\infty\frac{R^{t-1}}{1+R}
       \int_0^{\min(R,1/R)}S^{u-1}\,dS\,dR
 =\int_0^1\frac{R^{t+u-1}+R^{u-t}}{1+R}\,dR .
\]
Expanding the last denominator proves \eqref{eq:thirdalt} for
$u>0$, and analytic continuation gives the result near zero.

\subsection{Reading off the values}
The coefficients with $x=0$ follow from \eqref{exinv:thirds} and the
following three consequences of \eqref{eq:thirdgamma}.
\begin{align*}
 \mathcal F(0,y,0,0)&=\frac{2\pi}{3\sqrt3}\,3^{-y}
    \frac{\Gamma(1+y)}{\Gamma(1+y/3)^3},\\
 [z]\log\mathcal F(0,y,z,0)
 &=\sum_{k\ge0}\left(\frac1{3k+1+y}-\frac1{3k+2+y}\right),\\
 [h^2]\log\mathcal F(0,y,0,h)&=-\sum_{k\ge1}\frac1{(3k+y)^2}.
\end{align*}
The first line is the triplication formula. The last two follow
by logarithmic differentiation, with $y$ retained in the coefficients.
For instance the second line begins with
$\pi/(3\sqrt3)-yL(2,\chi_{-3})+y^2L(3,\chi_{-3})$.
Evenness in $h$ gives
\[
 \tfrac12[yh^2]\mathcal F
 =\frac{\pi}{3\sqrt3}
   \left(\frac{\pi^2\log3}{54}+\frac{2\zeta(3)}{27}\right),
\]
which is the value in \eqref{exinv:prmixed}.

For the coefficients involving $x$, split the terms of
\eqref{eq:thirdalt} according to parity. For $s>1$ this gives
\begin{flalign*}
 &\sum_{k\ge0}(-1)^k\left(\frac1{(3k+1)^s}+\frac1{(3k+2)^s}\right)
 =(1+2^{1-s})L(s,\chi_{-3}),&&\\
 &\sum_{k\ge0}(-1)^k\left(\frac1{(3k+1)^s}-\frac1{(3k+2)^s}\right)
 =(1-2^{1-s})(1-3^{-s})\zeta(s).&&
\end{flalign*}
The odd values $L(3,\chi_{-3})=4\pi^3/(81\sqrt3)$ and
$L(5,\chi_{-3})=4\pi^5/(729\sqrt3)$ follow by differentiating the
partial fraction expansion of $\pi\cot(\pi t)$ at $t=1/3$.

For instance at $y=h=0$ the logarithm of the product ratio in
\eqref{eq:thirdprod} is
\[
 \sum_{r\ge1}\frac1r\left[
 \sum_{j=n}^{2n-1}\frac{(z\chi_{-3}(j)-x)^r}{j^r}
 -\sum_{j=1}^{n-1}\frac{(z\chi_{-3}(j))^r}{j^r}\right].
\]
Exponentiating through degree two gives the numerator of
\eqref{exinv:zeta} as the negative of the mixed coefficient.
On the other side $-\tfrac12[xz]\mathcal F$ uses the second sum
at $s=3$, giving $13\zeta(3)/18$.

The script \mbox{\emph{example\_three.py}} checks the three ratios,
both columns of the table, the harmonic polynomials obtained from
\eqref{eq:thirdprod} and the coefficients of
\eqref{eq:thirdgamma} and \eqref{eq:thirdalt} by exact arithmetic.

\clearpage
\section{Ordinary Taylor coefficients for Example~\ref{ex:reflected}}\label{app:reflected}

\subsection{The reflected difference}
In \eqref{eq:thirdT} take
\[
 (a,b,c,d)=\tfrac13(s+y-t,1+s+z+t,1+s+y+t,s-z-t).
\]
Thus $E=A+B-C$ and $F=C+D-A$ as before. Put
\[
 \mathcal V(s,y,z,t)=\frac{1+s-z+t}{1+2s+y+z}\,\mathcal T(a,b,c,d),
 \qquad
 \mathcal D(s,y,z,t)=\frac{\mathcal V(s,y,z,t)-\mathcal V(s,y,z,-t)}{2t}.
\]
At $t=0$ take the analytic limit.
Write $\lambda_j=2s+y\chi_9(j)+z\chi_{-3}(j)$ and set
\[
 v_{3j}=s-z,\qquad v_{3j+1}=s+y,\qquad v_{3j+2}=s+z.
\]
The product in \eqref{eq:thirdprod} now gives
\begin{equation}\label{ref:V}
 \mathcal V(s,y,z,t)=\sum_{n=1}^{\infty}
 \frac{n+v_{n-1}+t}{n^2\binom{2n}{n}}
 \prod_{j=1}^{n-1}\left(1+\frac{v_{j-1}+t}{j}\right)
 \left(1+\frac{v_j-t}{j}\right)
 \prod_{j=1}^{2n}\frac{j}{j+\lambda_j}.
\end{equation}
Indeed, the arguments of $\mathcal F$ in \eqref{eq:thirdF} become
\[
 (x',y',z',h')=
 \bigl(1+2s+y+z,-(y+3z)/2,(z-y)/2,1+s+t+(y+z)/2\bigr).
\]
With $\eta'_j=y'\chi_9(j)-z'\chi_{-3}(j)$ the two numerator shifts
are $1+v_j+t$ and $v_j-t$, and $x'+\eta'_j=1+\lambda_{j+1}$.
Shifting the first and last products by one index supplies the factors
$(n+v_{n-1}+t)/(1+v_0+t)$ and $(1+\lambda_1)/(2n)$.
This proves \eqref{ref:V}. The grouping in Appendix~\ref{app:thirds}
applies here as well. Along the straight segment from the old shifts
to the new ones the beta shapes remain positive and $B+D>1$.
The ratios in \eqref{ref:V} tend locally uniformly to $1/4$.
For $y=z=0$ the product is even in $t$, so $\mathcal D(s,0,0,t)$
is the series in \eqref{ref:integral}.

\subsection{Coefficient combinations}
Apply the following operators to $\mathcal D$ at zero.
Equivalently, replace each $[m]$ by $[mt]$ and apply it to $\mathcal V$.
\begingroup
\renewcommand{\arraystretch}{1.27}
\par\smallskip\noindent\(\begin{array}{@{}ll@{\qquad\qquad}ll@{\qquad\qquad}ll@{}}
 \mbox{\eqref{ref:base}} &[1]&
 \mbox{\eqref{ref:ss}} &[s^2]&
 \mbox{\eqref{ref:ytt}} &[yt^2]\\
 \mbox{\eqref{ref:s}} &-\tfrac12[s]&
 \mbox{\eqref{ref:yy}} &2[y^2]&
 \mbox{\eqref{ref:ztt}} &[zt^2]\\
 \mbox{\eqref{ref:y}} &-[y]&
 \mbox{\eqref{ref:zz}} &2[z^2]&
 \mbox{\eqref{ref:four}} &2[t^4]\\
 \mbox{\eqref{ref:z}} &-[z]&
 \mbox{\eqref{ref:yz}} &[yz]&
 \mbox{\eqref{ref:sfour}} &-[st^4]\\
 \mbox{\eqref{ref:tt}} &-[t^2]&
 \mbox{\eqref{ref:stt}} &\tfrac12[st^2]&
 \mbox{\eqref{ref:six}} &-6[t^6]
\end{array}\)\par\smallskip
\endgroup
To see the terms proportional to $n$, take $[t]$ in \eqref{ref:V}.
The two products at $t=0$ are multiplied by
\[
 1+(n+v_{n-1})\sum_{j=1}^{n-1}
 \frac{v_j-v_{j-1}}{(j+v_{j-1})(j+v_j)} .
\]
Expand through degree two using
\[
 v_j-v_{j-1}=y\chi_{-3}(j)+z(3\chi_9(j)-2),\qquad
 v_j+v_{j-1}=2s+y\chi_9(j)-z\chi_{-3}(j).
\]
For the mixed coefficients involving $t$, retain the linear part in
$s,y,z$ of the $n$th summand of $\mathcal D$. After removing
$1/(n^2\binom{2n}{n})$ this is
\[
 \prod_{j=1}^{n-1}\left(1-\frac{t^2}{j^2}\right)
 \left[\sum_{j=1}^{n-1}
 \frac{1}{j^2-t^2}\bigl(j(v_j+v_{j-1})+n(v_j-v_{j-1})\bigr)
 -\sum_{j=1}^{2n}\frac{\lambda_j}{j}\right].
\]

\subsection{The ordinary harmonic sums}
Put $\theta=\pi/3$ and $\ell(u)=\log(2\sin(u/2))$.
The Fourier series of $-\ell$ gives
\[
 [s]\mathcal D(s,0,0,t)
 =-2\sum_{m=1}^\infty\frac{\cos(\theta t)-\cos(m\theta)}
 {m(m^2-t^2)} .
\]
Indeed, in the coefficient of $s$ in \eqref{ref:integral} replace
$-\ell(u)$ by $\sum_{m\ge1}r^m\cos(mu)/m$ and let $r\uparrow1$.
These sums equal $-\log|1-re^{iu}|$ and are bounded by
$C(1+|\log u|)$. Separating multiples of three in
$\cos(m\theta)=(-1)^m\cos(2m\pi/3)$ gives, for $p>1$,
\[
 \sum_{m\ge1}\frac{\cos(m\theta)}{m^p}
 =\tfrac12(1-2^{1-p})(1-3^{1-p})\zeta(p).
\]
The terms in $1,t^2,t^4$ give \eqref{ref:s}, \eqref{ref:stt} and
\eqref{ref:sfour}, respectively.

For \eqref{ref:ss} let $\xi=e^{i\theta}$, so $1-\xi=\bar\xi$.
Using principal logarithms, put
\[
 P(w)=\int_0^w\log^2(1-u)\,\frac{du}{u},\qquad
 Q(w)=\int_0^w\log u\,\log^2(1-u)\,\frac{du}{u}.
\]
Integration by parts and differentiation, respectively, give
\begin{align*}
 P(w)&=2\zeta(3)+\log^2(1-w)\log w
 +2\log(1-w)\operatorname{Li}_2(1-w)-2\operatorname{Li}_3(1-w),\\
 Q(w)+Q(1-w)&=\tfrac12\log^2 w\,\log^2(1-w)+Q(1).
\end{align*}
The gamma expansion gives
\[
 Q(1)=2[a^2b^2]\frac{\Gamma(1+a)\Gamma(1+b)}{\Gamma(1+a+b)}
 =-\frac{\zeta(4)}2 .
\]
The Fourier series for $\sum_{m\ge1}\cos(mu)/m^2$ and its integral
give $\Re\operatorname{Li}_2(\xi)=\theta^2/4$ and
$\Im\operatorname{Li}_3(\xi)=5\theta^3/6$. Hence
$\Im P(\xi)=\theta^3/6$ and $\Re Q(\xi)=(\theta^4-\zeta(4))/4$.
On the arc from $1$ to $\xi$, use
$\log(1-e^{iu})=\ell(u)+i(u-\pi)/2$ to obtain
\[
 \int_0^\theta(\theta-u)\ell(u)^2\,du
 =\theta\Im P(\xi)+\Re Q(\xi)-Q(1)
 +\frac14\int_0^\theta(\theta-u)(u-\pi)^2\,du
 =\frac{41\pi^4}{2160}.
\]
This integral is $\tfrac12[s^2]\mathcal D(s,0,0,0)$.

\subsection{The character sums}
At $s=0$ the series for $\mathcal V$ telescopes. Set
\[
 R_k=\frac{(\tfrac{1+y-t}{3})_k(\tfrac{2+y+t}{3})_k}
 {(\tfrac{1+y+z}{3})_k(\tfrac{2+y-z}{3})_k},
 \qquad
 \Pi_y(w)=\Gamma\left(\frac{1+y+w}{3}\right)
           \Gamma\left(\frac{2+y-w}{3}\right).
\]
By \eqref{eq:thirdT} the $k$th term of
$(z+t)\mathcal V(0,y,z,t)$ is $R_k-R_{k+1}$. Taking the limit gives
\begin{equation}\label{ref:gamma}
 \mathcal V(0,y,z,t)=\frac{1}{z+t}
 \left(1-\frac{\Pi_y(z)}{\Pi_y(-t)}\right),
\end{equation}
with a removable singularity at $z=-t$.
For all the entries in the table involving $y$ or $z$, use
\[
 \log\frac{\Pi_y(z)}{\Pi_y(-t)}
 =\sum_{r=1}^{4}\frac{(-1)^r}{r}
  \sum_{\substack{m\ge1\\3\nmid m}}
  \frac1{m^r}\bigl[(y+z\chi_{-3}(m))^r-(y-t\chi_{-3}(m))^r\bigr]
  +O\bigl((|y|+|z|+|t|)^5\bigr).
\]
Odd powers of the character give $L(r,\chi_{-3})$ and even powers
give $(1-3^{-r})\zeta(r)$. Only the odd case occurs at $r=1$,
where $L(1,\chi_{-3})=\pi/(3\sqrt3)$ by the cotangent expansion.
Exponentiating and applying the table gives the stated values.
For example, reflection in \eqref{ref:gamma} gives
\[
 [z]\mathcal D(0,0,z,t)
 =\frac{\theta t\cos(\theta t)-\sin(\theta t)}{\sqrt3\,t^3},
\]
whose constant and quadratic terms give \eqref{ref:z} and \eqref{ref:ztt}.

\clearpage
\section{Ordinary Taylor coefficients for Example~\ref{ex:apery}}\label{app:apery}

\subsection{The shift by one and two}
Fix $B,C$ and write $J(A,D)=\mathcal A(A-1,B-1,C-1,D-1)$.
In the notation of Section~2 put
\[
 X=A+B-1,\quad Y=C+D-1,\quad \lambda=B+D-1,\quad
 u=A+B-C,\quad v=C+D-A .
\]
Let $p_k$ denote the term of \eqref{ap:A} with index $k+1$.
The ratio $p_{k+1}/p_k=(A+k)(C+k)/((X+k+1)(Y+k+1))$ gives
\begin{align*}
 -\Delta_k\bigl((Y+k)p_k\bigr)&=\left(\lambda-\frac{Bu}{X+k+1}\right)p_k,\\
 -\Delta_k\bigl((X+k)p_k\bigr)&=\left(\lambda-\frac{Dv}{Y+k+1}\right)p_k .
\end{align*}
Both boundary terms vanish at infinity for $\Re(B+D)>1$.
Comparing the shifted summands in \eqref{ap:A} and summing gives
\[
 \lambda J(A,D)
 =\frac1X+u\left(J(A,D)-\frac A X J(A+1,D)\right)
 =\frac1Y+\frac{vD}{Y}J(A,D+1).
\]
Apply the first equality at $D+1$ and use the second to eliminate
$J(A,D+1)$. The result is
\[
 \lambda XYJ(A,D)=X+D-AuD\,J(A+1,D+1).
\]
One more application of the second equality gives
\begin{equation}\label{ap:step}
 \lambda XYJ(A,D)=X+D-
 \frac{AuD}{(\lambda+1)(Y+1)}
 \bigl[1+v(D+1)J(A+1,D+2)\bigr].
\end{equation}
At step $n$ take
\[
 (A,B,C,D)=(n+a,1+b,1+c,2n-1+d).
\]
Thus $u=n+a+b-c$ and $v=n+c+d-a$. Solving \eqref{ap:step} for
$J(A,D)$ gives the coefficient
\[
 -\frac{A}{X}\,\frac{u}{\lambda}\,\frac{v}{\lambda+1}\,
 \frac{D(D+1)}{Y(Y+1)}
\]
of the next integral. At the origin this equals $-n/(2(2n-1))$.
The product of its first $n-1$ values there is
$(-1)^{n-1}/\binom{2n-2}{n-1}$. Keeping the shifts and including
the factors of index $2n-1$ in the last product yields
\begingroup
\medmuskip=2.5mu \thickmuskip=4mu
\begin{equation}\label{ap:series}
\begin{aligned}
 \mathcal A
 &=\sum_{n=1}^{\infty}\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \left[\frac{2n}{n+a+b}+\frac{2n}{2n-1+d}
 -\frac{2n}{2n+b+d}\frac{n+a}{n+a+b}\frac{n+a+b-c}{2n+c+d}\right]\\
 &\quad{}\times\prod_{j=1}^{n-1}\frac{j+a}{j+a+b}
 \left(1+\frac{a+b-c}{j}\right)\left(1+\frac{c+d-a}{j}\right)
 \prod_{j=1}^{2n-1}\frac{j+d}{j+c+d}\,\frac{j}{j+b+d}.
\end{aligned}
\end{equation}
\endgroup
The multiplier tends locally uniformly to $-1/4$. In the double
integral for $\mathcal A(N+a,b,c,2N+d)$ the extra factor is
$(x(1-y)^2)^N$, and the gamma ratios grow at most polynomially in $N$.
The remainder therefore tends to zero locally uniformly, justifying
termwise expansion.

For \eqref{ap:S} put $a=t\pm x$, $c=t$ and $b=d=0$.
The first product becomes $\prod_{j<n}(1-x^2/j^2)$ and the
second is independent of the sign. The divided difference of the
square bracket is
\[
 \frac{2n}{(n+t)^2-x^2}+\frac1{2n+t}.
\]
Including $j=2n$ in the second product gives \eqref{ap:S}.

\subsection{Coefficient combinations}
Each row acts on $\mathcal A$ in \eqref{ap:series} or $\mathcal S$
in \eqref{ap:S}. All variables are set to zero after coefficient
extraction. For compactness the row for \eqref{ap:square} acts on
$\mathcal A(a,-t,0,t)$.
\begingroup
\renewcommand{\arraystretch}{1.15}
\par\smallskip\noindent\(\begin{array}{@{}ll@{\qquad}ll@{}}
 \text{Equation}&\text{Applied to }\mathcal A&
 \text{Equation}&\text{Applied to }\mathcal S\\[2pt]\hline
 \mbox{\eqref{ap:two}} &2[1]&
 \mbox{\eqref{ap:three}} &\tfrac25[1]\\
 \mbox{\eqref{ap:odd}} &-\tfrac15(3[a]+10[c])&
 \mbox{\eqref{ap:even}} &-2[t]\\
 \mbox{\eqref{ap:single}} &[a]+10[c]-10[d]&
 \mbox{\eqref{ap:five}} &2[x^2]\\
 \mbox{\eqref{ap:second}} &2[a^2]&
 \mbox{\eqref{ap:evensquare}} &4[t^2]\\
 \mbox{\eqref{ap:first}} &4([ab]-[a^2]-[ad])&
 \mbox{\eqref{ap:cube}} &-12[t^3]\\
 \mbox{\eqref{ap:oddsecond}} &8(2[b^2]-[a^2]-[ab]-[bc])&
 \mbox{\eqref{ap:mixsix}} &-2[x^2t]\\
 \mbox{\eqref{ap:oddsquare}} &8([a^2]-2[ac]+5[bc])&
 \mbox{\eqref{ap:seven}} &4[x^4]\\
 \mbox{\eqref{ap:square}} &-4([a^3]+2[a^2t]+2[at^2])&
 \mbox{\eqref{ap:mixseven}} &4[x^2t^2]\\
 \mbox{\eqref{ap:depth}} &8([a^3]-2[a^2c]-2[ac^2]+[abc])&
 \mbox{\eqref{ap:mixeight}} &-4[x^4t]\\
 \mbox{\eqref{ap:six}} &4[a^4]\\
 \mbox{\eqref{ap:eight}} &12[a^6]
\end{array}\)\par\smallskip
\endgroup
To express the right column in the original four variables, use
\[
 [x^{2r}t^m]\mathcal S
 =-\sum_{j=0}^m\binom{2r+1+j}{j}
 [a^{2r+1+j}c^{m-j}]\mathcal A
 =(-1)^m\binom{2r+2+m}{m}\zeta(2r+3+m).
\]
The first equality follows from the difference in \eqref{ap:S},
the second from the sum over $k$.

For the summands in the left column, the degree $r$ part of the
logarithm of the two products in \eqref{ap:series} is
\[
 \frac{(-1)^{r-1}}r
 \Bigl[\bigl(a^r+(a+b-c)^r+(c+d-a)^r-(a+b)^r\bigr)H_{n-1}^{(r)}
 +\bigl(d^r-(c+d)^r-(b+d)^r\bigr)H_{2n-1}^{(r)}\Bigr].
\]
Exponentiate and multiply by the rational factor. For instance,
at $b=d=0$ the linear part of that factor is $(-10a+3c)/(4n)$.
The direction $(a,c)=(3t,10t)$ cancels it, leaving just
$H_{2n-1}$ in \eqref{ap:odd}.

\subsection{Evaluation of the left column}
From \eqref{ap:A} we have
\[
 \mathcal A(a,0,c,0)=\sum_{k\ge1}\frac1{(k+a)(k+c)},\qquad
 \mathcal A(0,b,0,0)=\sum_{k\ge1}\frac1{(k+b)^2}.
\]
For the second formula integrate first in $y$ and put $u=1-x$.
Expanding \eqref{ap:A} and using symmetry of the two pairs gives
\begin{align*}
 [d]\mathcal A&=-2\zeta(3),\\
 [ad]\mathcal A=[bc]\mathcal A
 &=\sum_{k\ge1}\frac{H_k}{k^3}=\tfrac54\zeta(4),\\
 [ab]\mathcal A
 &=\sum_{k\ge1}\left(\frac{H_k}{k^3}+\frac{H_k^{(2)}}{k^2}\right)=3\zeta(4).
\end{align*}
Here $\zeta(3,1)=\zeta(4)/4$ and $\zeta(2,2)=3\zeta(4)/4$
follow from the shuffle and stuffle products of $\zeta(2)^2$.

For \eqref{ap:square} use
\[
 \mathcal A(a,-t,0,t)=\sum_{k\ge1}\frac1{k(k+a)}
 \prod_{j=1}^k\left(1+\frac{t(a-t)}{j(j+a)}\right)^{-1}.
\]
The two mixed coefficients cancel because $t$ occurs only through
$t(a-t)$. In the original variables their sum is
$(-[a^2b]+[a^2d]+[ab^2]-[abd]+[ad^2])\mathcal A$.
Finally,
\[
 [abc]\mathcal A
 =-\sum_{k\ge1}\left(\frac{H_k}{k^4}+\frac{H_k^{(2)}}{k^3}\right)
 =-2\zeta(5)-\zeta(4,1)-\zeta(3,2).
\]
The depth-two sum formula reduces the row for \eqref{ap:depth}
to $8\zeta(2,3)$. The two products of $\zeta(2)$ and $\zeta(3)$
give $2\zeta(3,2)+6\zeta(4,1)=\zeta(5)$, while
$\zeta(4,1)=2\zeta(5)-\zeta(2)\zeta(3)$. This gives \eqref{ap:depth}.

The script \mbox{\emph{example\_five.py}} checks all twenty summands
as polynomial identities in the harmonic numbers.

\clearpage
\section{Ordinary Taylor coefficients for Example~\ref{ex:golden}}\label{app:golden}

\subsection{Coefficient combinations}
Take ordinary coefficients in $p,t,q$ and set $R=1$ after any
differentiation. In the right column we double $t$ and $q$ before
extracting coefficients. This gives the same coefficient combinations for the
two kernels. The six sums in \eqref{gold:li6a}--\eqref{gold:li7c} are listed separately
in Section~\ref{sec:goldenpoly}.
\begingroup
\renewcommand{\arraystretch}{1.18}
\par\smallskip\noindent\(\begin{array}{@{}lcc@{}}
 \text{Coefficient}&\mathcal G_0(p,t,q;R)&\mathcal G_1(p,2t,2q;R)\\[2pt]\hline
 {[1]}&\mbox{\eqref{gold:one}}&\mbox{\eqref{gold:i}}\\
 {[p]}&\mbox{\eqref{gold:p}}&\\
 -[q]&\mbox{\eqref{gold:q}}&\mbox{\eqref{ap:three}}\\
 -[t^2]&\mbox{\eqref{gold:t}}&\mbox{\eqref{gold:it}}\\
 {[q^2]}&\mbox{\eqref{gold:qq}}&\\
 -[pq]-2[q^2]&\mbox{\eqref{gold:pq}}&\\
 {[qt^2]}&\mbox{\eqref{gold:qt}}&\mbox{\eqref{gold:iqt}}\\
 -4[q^3]-5[qt^2]&\mbox{\eqref{gold:pi4}}&\mbox{\eqref{ap:five}}\\
 2[t^4]&\mbox{\eqref{gold:t4}}&\mbox{\eqref{gold:it4}}\\
 -8([q^5]+[q^3t^2])-10[qt^4]&\mbox{\eqref{gold:pi6}}&\mbox{\eqref{ap:seven}}\\
 -6[t^6]&\mbox{\eqref{gold:t6}}&\\[3pt]
 \text{Coefficient}&\partial_R\mathcal G_0(p,t,q;R)&
 \tfrac12\partial_R\mathcal G_1(p,2t,2q;R)\\[2pt]\hline
 {[1]}&&\mbox{\eqref{gold:di}}\\
 {[p]}&\mbox{\eqref{gold:dp}}&\\
 -[t^2]&\mbox{\eqref{gold:dt}}&\mbox{\eqref{gold:dit}}\\
 2[t^4]&\mbox{\eqref{gold:dt4}}&\mbox{\eqref{gold:dit4}}\\
 -6[t^6]&\mbox{\eqref{gold:dt6}}&
\end{array}\)
\par\endgroup

\subsection{The two beta integrals}
Let $\mathcal A_Y$ denote the combination of the two integrals
preceding \eqref{ap:A}, each restricted to $0<y<Y$.
For $c=j+q$ and $d=-(1+c)/2$, the function in \eqref{gold:G}
is the even part in $t$ of
\[
 (A+B-1)\frac{\Gamma(1+c)\Gamma(1+d)}{\Gamma(1+c+d)}
 \mathcal A_Y(A-1,B-1,c,d).
\]
Cancel the gamma factors before setting $p=q=0$. This leaves the
normalized beta density in $x$ and the factor $y^c(1-y)^d$ in $y$,
even when $A+B=1$ or $d=-1$.

Write $R=2\sinh V$, so $Y=1-e^{-2V}$. At $p=0$ the series are
\begin{align*}
 \mathcal G_0(0,t,q;R)
 &=\sum_{n=0}^\infty\frac{(-1)^n\binom{2n}{n}}{16^n}
 \frac{R^{2n+1+q}}{2n+1+q}
 \prod_{k=1}^n\left(1-\frac{t^2}{(2k-1)^2}\right),\\
 \mathcal G_1(0,t,q;R)
 &=\sum_{n=1}^\infty\frac{(-1)^{n-1}}{n^2\binom{2n}{n}}
 \frac{2nR^{2n+q}}{2n+q}
 \prod_{k=1}^{n-1}\left(1-\frac{t^2}{4k^2}\right).
\end{align*}
For $j=1$ we have increased the summation index by one.
To evaluate the two series, first integrate the pole $1/(1-xy)$
against the normalized beta density. Expansion in powers of $y$
gives $(1-y)^{-(1+t)/2}$ for $j=0$ and
$2((1-y)^{-t/2}-1)/(ty)$ for $j=1$. Reflection replaces $t$ by
$-t$. Averaging and putting $y=1-e^{-2v}$ gives
\begin{align*}
 \mathcal G_0(0,t,q;R)&=2\int_0^V(2\sinh v)^q\cosh(tv)\,dv,\\
 \mathcal G_1(0,t,q;R)&=4\int_0^V(2\sinh v)^q\frac{\sinh(tv)}t\,dv.
\end{align*}
In particular, at $q=0$ the integrals are $2\sinh(tV)/t$ and
$4(\cosh(tV)-1)/t^2$. Since $V=\log\varphi$ and
$dV/dR=1/\sqrt5$ at $R=1$, these give all the rows involving
only $t$ and $R$. On the series side the harmonic polynomials
follow by taking logarithms of the products.

\newpage
\subsection{Diagonal coefficients and zeta values}
Write $L=\log\varphi$, $\rho=\varphi^{-1}$ and
$b(v)=\log(2\sinh v)$. For $j=0,1$ and $m=2k+1+j$, $k\ge0$, put
\[
 D_{j,m}=[t^{m-j}]\mathcal G_j(0,t,t;1),\qquad
 C_{j,m}=[qt^{m-1-j}]\mathcal G_j(0,t,q;1).
\]
Here the arguments of $\mathcal G_1$ are unscaled.
Splitting the hyperbolic functions and substituting
$u=e^{2v}-1$ and $u=1-e^{-2v}$ gives
\[
 2^{1-j}m!D_{j,m}=\int_0^\varphi\frac{\log^m u}{1+u}\,du
 +(-1)^j\int_0^\rho\frac{\log^m u}{1-u}\,du .
\]
Inverting $u$ on $(1,\varphi)$ doubles the integral over $(0,1)$
with denominator $1+u$ for $j=0$ and cancels it for $j=1$.
In the remaining integral on $(0,\rho)$ put $u=e^{-v}$. Then
\[
 2^{1-j}m!D_{j,m}=-2(1-j)m!(1-2^{-m})\zeta(m+1)
 -\int_L^\infty v^m(\coth v-1)\,dv+\frac{L^{m+1}}{m+1}.
\]
The integral from zero to infinity is $2^{-m}m!\zeta(m+1)$.
Integrating by parts, using $b'(v)=\coth v$ and $b(L)=0$, gives
$\int_0^L v^m\coth v\,dv=-m!\,C_{j,m}/2^{1+j}$. Thus
\begin{align*}
 -4D_{0,2k+1}-C_{0,2k+1}&=4(1-2^{-2k-2})\zeta(2k+2),\\
 -4D_{1,2k+2}-C_{1,2k+2}&=2^{-2k}\zeta(2k+3).
\end{align*}
For $k=0,1,2$ the first table uses the factors $k!$ and
$2^{2k+1}k!$, respectively. The right column recovers \eqref{ap:three}, \eqref{ap:five} and \eqref{ap:seven}.

\subsection{Logarithmic moments}
Expanding $b(v)=v+\log(1-e^{-2v})$ gives, for integers $m\ge0$,
\[
 \int_0^L v^m b(v)\,dv
 =\frac{L^{m+2}}{m+2}+\frac{m!}{2^{m+1}}
 \left[\sum_{k=0}^m\frac{(2L)^k}{k!}
 \operatorname{Li}_{m+2-k}(\rho^2)-\zeta(m+2)\right].
\]
For $m=0,1$ the integrals are $-\pi^2/20$ and $-\zeta(3)/20$,
by \eqref{gold:q} and \eqref{ap:three}. Indeed,
$[q]\mathcal G_1(0,0,q;1)=-\zeta(3)/5$. Thus
\[
 \operatorname{Li}_2(\rho^2)=\frac{\pi^2}{15}-L^2,\qquad
 \operatorname{Li}_3(\rho^2)=\frac45\zeta(3)-\frac{2\pi^2}{15}L+\frac23L^3.
\]
The cases $m=2,3$ give \eqref{gold:qt} and \eqref{gold:iqt}
with factors $1$ and $16/3$.

\subsection{The first variation in the beta parameters}
At $j=t=0$ the logarithmic derivative of the $n$th beta ratio
with respect to $p$ at zero is $H_{2n}-H_n$. Write
$f(s)=[p]\partial_s\mathcal G_0(p,0,0;s)$.
Since the increment of $H_{2n}-H_n$ is $1/(2n(2n-1))$,
comparison of successive coefficients gives
\[
 (4+s^2)f'(s)+sf(s)=-\frac4s\bigl(\sqrt{1+s^2/4}-1\bigr).
\]
For $C(v)=\cosh v\,f(2\sinh v)$ this gives $C'(v)=-\tanh(v/2)$.
As $C(0)=0$, we get $C(v)=2\log2-v-2\log(1+e^{-v})$,
which at $v=L$ yields \eqref{gold:dp}. At $R=1$,
\[
 [p]\mathcal G_0=2\int_0^L C(v)\,dv,\quad
 [q^2]\mathcal G_0=\int_0^L b(v)^2\,dv,\quad
 [pq]\mathcal G_0=2\int_0^L b(v)C(v)\,dv .
\]
To evaluate these, use $b(v)=v+\log(1-e^{-v})+\log(1+e^{-v})$.
For the mixed row, $b+C=2\log2+\log(1-e^{-v})-\log(1+e^{-v})$,
so the product of the two logarithms cancels. For $-1\le x\le1$ put
$W(x)=\int_0^x\log^2(1-u)\,du/u$. For $0<x<1$, differentiation gives
\[
 W(x)=2\zeta(3)+\log^2(1-x)\log x+2\log(1-x)\operatorname{Li}_2(1-x)
 -2\operatorname{Li}_3(1-x).
\]
Substitution gives $W(-x)=W(x/(1+x))+\tfrac13\log^3(1+x)$.
Also $W(1)=2\zeta(3)$ and $W(-1)=\zeta(3)/4$. For the latter,
add the integrals of $\log^2(1-u^2)$ and
$\log^2((1-u)/(1+u))$ against $du/u$ on $(0,1)$.
The substitutions $z=u^2$ and $z=(1-u)/(1+u)$ give
$\zeta(3)$ and $7\zeta(3)/2$, respectively.
For the terms linear in the logarithms use
$d\operatorname{Li}_k(\pm e^{-v})=-\operatorname{Li}_{k-1}(\pm e^{-v})\,dv$
with $\operatorname{Li}_1(z)=-\log(1-z)$.
Substitution of the endpoint values, using $1-\rho=\rho^2$,
dilogarithm reflection and
$\operatorname{Li}_k(\rho)+\operatorname{Li}_k(-\rho)
=2^{1-k}\operatorname{Li}_k(\rho^2)$, gives
\eqref{gold:p}, \eqref{gold:qq} and \eqref{gold:pq}.

\newpage
\subsection{The polylogarithms of weights six and seven}\label{sec:goldenpoly}
To obtain the odd harmonic orders in \eqref{gold:li6b}
and \eqref{gold:li7b}, retain the two terms of the reflection
separately. In the integral for $j=0$ put
$\alpha=(1+p+w)/2$, $\beta=(1+p-w)/2$ and insert the factor
$(\varphi\sqrt{1-y})^x$ before averaging. This factor is $1$
at $y=\rho$. The resulting integral is
\[
 \mathcal J(p,w,q,x)=\frac{\varphi^x}{\B(\alpha,\beta)}
 \int_0^\rho\!\int_0^1
 \frac{u^{\alpha-1}(1-u)^{\beta-1}y^q(1-y)^{(x-q-1)/2}}{1-uy}\,du\,dy .
\]
The even part of $\mathcal J(p,t,q,0)$ in $t$ is
$\mathcal G_0(p,t,q;1)$. We use the three first variations
\[
 \mathcal Q(t)=[q]\mathcal G_0(0,t,q;1),\quad
 \mathcal T(t)=[q]\mathcal J(0,t,q,-t),\quad
 \mathcal D(t)=[p]\mathcal J(p,0,p,t).
\]
The following table pairs the two weights.
\begingroup
\renewcommand{\arraystretch}{1.28}
\par\smallskip\noindent\(\begin{array}{@{}ll@{\qquad}ll@{}}
 \text{Equation}&\text{Weight six}&\text{Equation}&\text{Weight seven}\\[2pt]\hline
 \mbox{\eqref{gold:li6a}}&-2[t^4]\mathcal Q&
 \mbox{\eqref{gold:li7a}}&2([q^6]+[q^4t^2]+[q^2t^4])\mathcal G_0(0,t,q;1)\\
 \mbox{\eqref{gold:li6b}}&[t^4](\mathcal Q-\mathcal T)&
 \mbox{\eqref{gold:li7b}}&-\tfrac2{\sqrt5}[t^5]\mathcal T\\
 \mbox{\eqref{gold:li6c}}&2[t^4](\mathcal D+\mathcal Q-2\mathcal T)&
 \mbox{\eqref{gold:li7c}}&-\tfrac6{\sqrt5}[t^5](\mathcal D+2\mathcal T)
\end{array}\)
\par\endgroup

\subsection{The odd harmonic orders}
Write $d_n=2n+1$ and
\[
 c_n(p,w)=\frac{(-1)^n((1+p+w)/2)_n((1+p-w)/2)_n}{(1+p)_{2n}}.
\]
Set $s=y/\sqrt{1-y}=2\sinh v$. Multiplying the pole by
$(1-(1-u)y)/(1-(1-u)y)$ gives the numerator
$1-y/2+(u-1/2)y$ over $1-y+u(1-u)y^2$.
Expanding as in \eqref{gold:G}, the beta average of $2u-1$ in
term $n$ is $w/(d_n+p)$. Hence
\[
 \mathcal J=\sum_{n\ge0}c_n(p,w)
 \left(M_n+\frac{wN_n}{d_n+p}\right),\qquad
 (M_n,N_n)=\int_0^1 s^{2n+q}e^{x(L-v)}(1,\tanh v)\,ds .
\]
Integrate the derivatives of $s^{d_n+q}e^{x(L-v)}$ and
$s^{2n+q}\sqrt{4+s^2}\,e^{x(L-v)}$ to obtain
\[
 (d_n+q)M_n=1+xN_n,\qquad
 (d_n+q)N_n+4(2n+q)N_{n-1}=\sqrt5+xM_n\quad(n\ge1).
\]
The first equation also holds at $n=0$. Eliminating $M_n$ and
using the ratio $c_n(q,x)/c_{n-1}(q,x)$ gives the telescoping sum
\[
 c_j(q,x)\frac{(d_j+q)^2-x^2}{d_j+q}N_j
 =-\sum_{n>j}c_n(q,x)\left(\sqrt5+\frac{x}{d_n+q}\right).
\]
All series converge locally uniformly near the origin since
$s^2u(1-u)\le1/4$ and the ratios of the two beta factors grow
at most polynomially in the index.

For $(p,w,x)=(0,t,-t)$ the coefficient of $N_j$ inside the
parentheses, after eliminating $M_j$, is $qt/(d_j(d_j+q))$.
The tail can therefore be evaluated at $q=0$ when extracting $[q]$.
Reversing the two sums gives
\[
 \mathcal T(t)=\mathcal Q(t)-\sum_{n\ge0}c_n(0,t)
 \left(\sqrt5-\frac{t}{d_n}\right)U_n(t),\qquad
 U_n(t)=\sum_{j=0}^{n-1}\frac{t}{d_j(d_j^2-t^2)} .
\]
In particular $[t^{2r-1}]U_n=H_{2n}^{(2r+1)}(\chi_4)$ for $r\ge1$.
This gives \eqref{gold:li6b} and \eqref{gold:li7b} on expanding
$c_n(0,t)$. For the other direction use
\[
 \frac{c_j(p,0)}{c_j(p,t)}\frac{t}{(d_j+p)^2-t^2}
 =\frac1t\left(\frac{c_{j+1}(p,0)}{c_{j+1}(p,t)}
              -\frac{c_j(p,0)}{c_j(p,t)}\right).
\]
The inner sum now telescopes, giving
\[
 \mathcal J(p,0,p,t)=\sum_{n\ge0}
 \left(\frac{c_n(p,t)}{d_n+p}
 +\sqrt5\,\frac{c_n(p,t)-c_n(p,0)}t\right).
\]
Since $[p]\log(c_n(p,t)/c_n(0,t))=H_{2n}-H_n+2tU_n(t)$,
the terms involving $U_n$ cancel in the even part of
$\mathcal D+\mathcal Q-2\mathcal T$ and in the odd part of
$\mathcal D+2\mathcal T$. The remaining coefficients give the
factors $H_{2n}-H_n$ in \eqref{gold:li6c} and \eqref{gold:li7c}.

\newpage
\subsection{Evaluation of the six coefficients}
For $p=0$ the beta integral is $(1-y)^{-(1+w)/2}$.
Putting $y=1-e^{-2v}$ gives
$\mathcal J(0,w,q,x)=2\int_0^L e^{qb(v)+wv+x(L-v)}\,dv$.
For $\mathcal D$ use the first variation $C(v)$ computed above.
Since $b(v)+C(v)=\log(4\tanh(v/2))$, we obtain
\begin{align*}
 \mathcal Q(t)&=2\int_0^L b(v)\cosh(tv)\,dv,\\
 \mathcal T(t)&=2\int_0^L b(v)e^{t(2v-L)}\,dv,\\
 \mathcal D(t)&=2\int_0^L\log(4\tanh(v/2))\,e^{t(L-v)}\,dv.
\end{align*}
The logarithmic moments above evaluate the first two integrals
through degree five. For the third, expand
$\log\tanh(v/2)=-2\sum_{k\ge1,\ k\ {\rm odd}}e^{-kv}/k$.
The integrated series is absolutely convergent. Using
\[
 \frac1{m!}\int_0^L(L-v)^m e^{-kv}\,dv
 =\sum_{j=0}^m\frac{(-1)^j L^{m-j}}{(m-j)!\,k^{j+1}}
 -\frac{(-1)^m\rho^k}{k^{m+1}}
\]
at $m=4,5$ produces the differences
$\operatorname{Li}_{m+2}(\rho)-\operatorname{Li}_{m+2}(-\rho)$
in \eqref{gold:li6c} and \eqref{gold:li7c}.

For \eqref{gold:li7a}, split the hyperbolic cosine as in the
diagonal calculation. The exponent is now even, so inversion
on $(1,\varphi)$ gives
\[
 2\cdot6!\,[t^6]\mathcal G_0(0,t,t;1)
 =\frac{L^7}{7}+2\int_0^\rho\frac{\log^6 u}{1-u^2}\,du.
\]
Subtract the pure $t^6$ coefficient before doubling. Expanding
$1/(1-u^2)$ shows that the entry in the table equals
\[
 \sum_{j=0}^6\frac{L^j}{j!}
 \bigl(\operatorname{Li}_{7-j}(\rho)-\operatorname{Li}_{7-j}(-\rho)\bigr)
 -\frac{L^7}{1680}.
\]
Dilogarithm reflection gives
$\operatorname{Li}_2(\rho)=\pi^2/10-L^2$. Together with the
values at $\rho^2$ and the duplication formula, this yields
\eqref{gold:li7a}.

The script \mbox{\emph{example\_six.py}} checks the coefficient
combinations with rational arithmetic and evaluates all twenty-eight
series numerically.

\clearpage
\section{Coefficient extractions for Examples~\ref{ex:twol} and~\ref{ex:samel}}\label{app:products}

\subsection{The product for conductors three and four}
Put $x=(2+\alpha)/12$ and $y=(3+\beta)/12$ in \eqref{lp:phi}.
By \eqref{lp:all34}, the product in \eqref{lp:34} is
$-\tfrac12[\alpha\beta]\Phi(x,y)$. Let $T_n$ denote the first $n$
terms of $T$. Factoring the $n$th summand of $\Phi/2$ as $BV$, we get
\begin{align*}
 B&=\frac{(-1)^n}{144n\binom{2n}{n}}
 \frac{(x+y)_n(1-x-y)_{n-1}(y-x)_n(1-y+x)_{n-1}}
 {(\tfrac12+x)_n(\tfrac12-x)_n(\tfrac12+y)_n(\tfrac12-y)_n},\\
 V&=144\left(5n^2-3n+\tfrac12-x^2-y^2\right)
 \frac{T_n(x)-T_n(y)}2+\frac{144(x^2-y^2)}n .
\end{align*}
Here we used $z\prod_{k=1}^{n-1}(k^2-z^2)=(z)_n(1-z)_{n-1}$.
The negative of $B(0,0)$ is the binomial factor in \eqref{lp:34},
as follows from
\[
 (\tfrac1{12})_n(\tfrac5{12})_n(\tfrac7{12})_n(\tfrac{11}{12})_n
 =\frac{(12n)!(2n)!}{12^{6n}(6n)!(4n)!}.
\]
In the numerator of $B$ the integers obtained by clearing the
denominator $12$ are precisely those coprime to $12$ up to $12n-7$.
On the classes $1,5,7,11$ the signs of the $\alpha$ and $\beta$
increments are $(-,+,-,+)$ and $(+,+,-,-)$, respectively.
Taking logarithms and including the four denominator factors gives,
modulo $(\alpha^2,\beta^2)$,
\[
 \frac{B}{B(0,0)}\equiv
 1+X\alpha+Y\beta+
 \bigl(XY+H_{12n-7}^{(2)}(\chi_{12})\bigr)\alpha\beta .
\]
In the same quotient ring,
\[
 V\equiv(p-4\alpha-6\beta)
 \left(F+\tfrac38 H_{3n}^{(2)}(\chi_{-3})\alpha
        -\tfrac23 H_{4n}^{(2)}(\chi_{-4})\beta\right)
 +\frac{-5+4\alpha-6\beta}{n}.
\]
Taking $-[\alpha\beta]BV$ gives \eqref{lp:34}.

\subsection{Two weights for the same character}
For $d=3,4$ put $a=\tfrac12-1/d$, $x=a+z/d$, $y=a-z/d$.
At $r=1/2$ partial fractions give $U_n=d^2 A_{d,n}(z)/(4a)$,
where
\[
 A_{d,n}(z)=\sum_{k=1}^{dn}\frac{\chi_{-d}(k)}{k^2-z^2},
 \qquad
 C_{d,n}(z)=
 \frac{\prod_{j=1}^{n-1}(1-4z^2/(d^2j^2))}
      {\prod_{1\le k\le dn,\ (k,d)=1}(1-z^2/k^2)}.
\]
The factor $C_{d,n}$ is the quotient of the products in
\eqref{lp:master} at $z$ and at zero. Using
$(\tfrac13)_n(\tfrac23)_n=(3n)!/(27^n n!)$ and
$(\tfrac12)_n=(2n)!/(4^n n!)$ gives
\begingroup
\medmuskip=2mu \thickmuskip=3mu \thinmuskip=2mu
\begin{align*}
 A_{3,\infty}(z)^2
 &=\sum_{n=1}^\infty\frac{(-27)^{n-1}C_{3,n}(z)}
 {n^3\binom{2n}{n}^2\binom{3n}{n}}
 \left[\left(15n-4-\frac{2z^2}{3n-1}\right)A_{3,n}(z)+\frac2{3n(3n-1)}\right],\\
 \frac{A_{4,\infty}(z)^2}{4}
 &=\sum_{n=1}^\infty\frac{(-256)^{n-1}C_{4,n}(z)}
 {n^3(2n-1)\binom{2n}{n}\binom{4n}{2n}^2}
 \left[(40n^2-24n+3-z^2)A_{4,n}(z)+\frac1{2n}\right].
\end{align*}
\endgroup
The constant terms give \eqref{lp:33} and \eqref{lp:44}. Since
$[z^2]A_{d,n}=H_{dn}^{(4)}(\chi_{-d})$ and
\[
 [z^2]C_{d,n}=\sum_{\substack{1\le k\le dn\\(k,d)=1}}\frac1{k^2}
 -\frac4{d^2}H_{n-1}^{(2)},
\]
the quadratic terms give \eqref{lp:33mix} and \eqref{lp:44mix}.
The script \mbox{\emph{l\_products.py}} checks the two differences
and the series in Section~\ref{sec:products}.

\clearpage

\section*{Declaration of AI use}
The author used OpenAI Codex (GPT-6) to explore ways to couple WZ seeds,
identify parameter shifts, derive series identities, develop proofs,
and draft and revise the manuscript. Codex also helped write and run
the accompanying Python scripts for symbolic and numerical checks.
The author is responsible for the mathematical results, the exposition,
and the code.

\end{document}